\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,mathtools,tikz,microtype}
\usepackage[margin=1.17in,headheight=14pt]{geometry}
\usepackage[colorlinks,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black]{hyperref}
\hypersetup{pdftitle={Random tetrahedra and the three-dimensional Sylvester problem},pdfauthor={Mingchang Liu}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\newcommand{\Prb}{\mathbb P}
\newcommand{\ind}{\mathbf1}

\DeclareMathOperator{\conv}{conv}

\DeclareMathOperator{\Var}{Var}
\DeclareMathOperator{\Cov}{Cov}

\usetikzlibrary{calc}

\title{Random tetrahedra and the three-dimensional Sylvester problem}
\author{Mingchang Liu}
\date{}
\begin{document}
\begin{abstract}
Among three-dimensional polytopes with at most six vertices or at most five facets, tetrahedra alone maximize the expected volume fraction spanned by four independent uniform points. We also prove strict comparison under a covariance criterion, near central symmetry, and for nontetrahedral bodies occupying at least \(74/75\) of an enclosing tetrahedron. An identity transfers these results to five points. For affine images of bodies of constant width, the normalized volume of the zonoid trimmed region is strictly smaller than for a tetrahedron at every retained mass. This gives strict comparison for every sample size \(N\ge4\).
\end{abstract}
\maketitle
\section{Four points in a convex body}
Let \(X_1,\ldots,X_N\) be independent and uniform in a compact convex body \(K\subset\R^3\) with interior. Write
\[
 C_K(N)=\frac{\E|\conv(X_1,\ldots,X_N)|}{|K|}
\]
for the expected fraction of its volume occupied by the hull. The fraction is affine invariant. Write \(T\) for a tetrahedron. Buchta and Reitzner \cite{BR} calculated
\[
       D=C_T(4)=\frac{13}{720}-\frac{\pi^2}{15015}.
\]
Whether \(C_K(4)\le D\) for every \(K\) remains open. The vertex motion of Dalla and Larman \cite{DL}, combined with the shadow-system inequality of Campi, Colesanti and Gronchi \cite[Theorem~3.1]{CCG}, gives the comparison for at most five vertices, as explained in \cite{AB}. A polytope combinatorially equivalent to a triangular prism already exhibits the difficulty of the next case. Its triangular faces need not be parallel, and its combinatorial type alone gives no uniform separation from a tetrahedron.
\begin{theorem}\label{thm:finite}
If \(K\) is a three-dimensional polytope with at most five facets or at most six vertices, then \(C_K(N)\le C_T(N)\) for \(N=4,5\). Equality holds precisely for tetrahedra.
\end{theorem}
A local motion of one vertex excludes all maximizers with six vertices except a combinatorial triangular prism. Two tetrahedral enclosures give determinant bounds for a prism (Figure~\ref{fig:cuts}). Both enclosures degenerate at a family of prisms with parallel lateral edges. There the covariance criterion below gives the strict inequality. A finite certificate combines the three tests over the full parameter range.

Put \(V(K)=|K|/\sqrt{\det\Cov X_1}\). For a tetrahedron \(V=40\sqrt5/3\), and for a ball \(V=20\sqrt5\,\pi/3\). For \(o\in\operatorname{int}K\) the asymmetry about \(o\) is the smallest \(s\ge1\) for which \(-(K-o)\subset s(K-o)\).
\begin{theorem}\label{thm:other}
For \(N=4,5\) one has \(C_K(N)<C_T(N)\) under each of the following conditions.
\begin{enumerate}
\item \(V(K)\ge133/4\).
\item For some \(o\), the asymmetry about \(o\) is at most \(13/12\), or \(|K\triangle(2o-K)|/(2|K|)\le1/150\). In particular this applies to every centrally symmetric body.
\item \(K\) is not a tetrahedron and is contained in a tetrahedron \(T'\) with \(1-|K|/|T'|\le1/75\).
\end{enumerate}
\end{theorem}
In the last condition we may replace \(T'\) by a minimum-volume enclosing tetrahedron. Its missing fraction can only decrease. To see existence, take a ball in \(K\). The convex hull of the ball and a vertex outside it has volume growing at least linearly with the distance of the vertex from its center. An upper bound on tetrahedron volume thus bounds the vertices, and one can pass to a convergent subsequence.

For \(0<s<1\), the zonoid trimmed region \(B_K(s)\) of the uniform law \cite{KM} is the set of means \(s^{-1}\E[X_1 f(X_1)]\) with \(0\le f\le1\) measurable and \(\E f(X_1)=s\).
\begin{theorem}\label{thm:width}
If \(K\) is an invertible affine image of a three-dimensional body of constant width, then \(|B_K(s)|/|K|<|B_T(s)|/|T|\) for every \(0<s<1\), and \(C_K(N)<C_T(N)\) for every integer \(N\ge4\).
\end{theorem}
Here width refers to the distance between parallel supporting planes in each direction before applying the affine map.

For five points in general affine position, the preimage of almost every point of their hull under the barycentric map from the four-simplex is a segment. It has exactly two endpoints on the boundary and each endpoint has precisely one zero coordinate. The exceptions lie in hulls of triples or on the boundary. Exactly two of the five tetrahedra obtained by deleting a point therefore cover almost every point of the hull. Integrating and taking expectations gives
\begin{equation}\label{eq:five}
                  C_K(5)=\tfrac52 C_K(4).
\end{equation}

\section{A bound from the covariance matrix}\label{sec:sp-inertia}

We first prove the volume criterion of Theorem~\ref{thm:other}.
At prescribed covariance the ball gives a useful upper bound for
the \emph{unnormalized} expected volume.  To compare the fractions,
we must also account for the smaller volume of \(K\).  We estimate
the loss in the first comparison in terms of this difference.

\subsection{Two uses of a lift zonoid}

For a finite positive measure \(\mu\) of bounded support in \(\R^3\)
write
\[
 Z(\mu)=\left\{\int(1,x)f(x)\,d\mu(x):0\le f\le1\right\},\qquad
 \mathcal J(\mu)=\int |\conv(x_1,\ldots,x_4)|\,d\mu^4 .
\]
The functions defining \(Z(\mu)\) are measurable.  This compact
convex set has support function \(\int(b+u\cdot x)_+\,d\mu(x)\)
in direction \((b,u)\).  Compactness follows by weak star
compactness of the admissible functions.  The support formula gives
additivity under Minkowski addition.  We use
\begin{equation}\label{eq:sp-lift}
                 \mathcal J(\mu)=4|Z(\mu)|.
\end{equation}
Indeed, for a finite atomic measure its lift is the sum of the
segments generated by the vectors \(\mu(\{x\})(1,x)\).  Its volume
is the sum of absolute determinants over unordered sets of four
generators.  To see this, adjoin one segment at a time.  The volume
increment is its length times the volume of the orthogonal projection
of the preceding sum onto the perpendicular space.  Induction on
dimension gives the formula by expanding the determinant along the
new direction.  Each tetrahedron volume in \(\mathcal J\) is the
absolute determinant of its augmented vertices divided by \(3!\),
and each unordered set occurs \(4!\) times.  Approximate a general
\(\mu\) weakly by finite atomic measures on a common compact set.
The support functions converge uniformly on the sphere by
equicontinuity, and the integrals converge by continuity of the
volume integrand.  This proves \eqref{eq:sp-lift}.  Brunn--Minkowski
now gives concavity of \(\mathcal J(\mu)^{1/4}\) in the measure.

For a probability measure put \(D_s(\mu)=\{z:(s,z)\in Z(\mu)\}\).
For normalized volume \(\mu_K\) on \(K\), this is \(sB_K(s)\).
Write \(\mathcal J(K)=\mathcal J(\mu_K)=|K|C_K(4)\).  Slicing gives
\(\mathcal J(K)=4\int_0^1|D_s(\mu_K)|\,ds\).

We will also use \eqref{eq:sp-lift} at the tetrahedron.  In
barycentric coordinates on \(T\) define
\begin{equation}\label{eq:sp-pin}
 g(x)=D^{-1}\E|\det[x,X_1,X_2,X_3]| ,
\end{equation}
where the three random columns are independent uniform points in
\(T\).  The determinant in absolute value is a volume fraction when
\(x\in T\).  Thus \(g\) is the ratio to \(D\) of the expected
fraction when one point is fixed at \(x\).  It has average one on
\(T\), is convex on \(\R^4\), and is invariant under permutations.

\begin{lemma}\label{lem:sp-tangent}
Suppose \(K\subset T\) and \(0<p=1-|K|/|T|<1\).  If \(X\) is
uniform on \(T\setminus K\), then
\begin{equation}\label{eq:sp-tangent}
       \frac{C_K(4)}D\le\frac{(1-p\,\E g(X))^4}{(1-p)^5}.
\end{equation}
\end{lemma}

\begin{proof}
Subtract \(t\) times the restriction of \(\mu_T\) to the missing
region from \(\mu_T\), for \(0\le t\le1\).  The derivative of the
fourfold integral at zero is \(-4p\,\E g(X)\mathcal J(T)\).
Apply the tangent bound for its fourth root at zero.  At \(t=1\)
the remaining measure is \((1-p)\mu_K\), so
\[
 (1-p)\mathcal J(K)^{1/4}\le \mathcal J(T)^{1/4}(1-p\,\E g(X)).
\]
After taking fourth powers, dividing by the actual volumes gives
the fifth factor of \(1-p\).
\end{proof}

\subsection{Comparison with a ball}

Let \(B\) be the unit ball.  Apply an affine map to \(K\) so that
for \(X\) uniform in \(K\), \(\E X=0\) and \(\Cov X=I_3/5\),
as for \(B\).  Write \(\rho\) for the radial function of \(K\).
With \(d\sigma\) denoting area on the unit sphere, choose \(\theta\)
with probability measure \(\rho^3d\sigma/(3|K|)\) and put
\(U=\rho(\theta)^2\).  By polar integration,
\begin{equation}\label{sp:radial}
 \E U=1,\qquad \E U^{-3/2}=\frac{|B|}{|K|}
       =\frac{4\pi5^{3/2}}{3V(K)}=:q .
\end{equation}
Indeed \(X\) has the law of \(r\rho(\theta)\theta\) for \(r\)
independent of \(\theta\) with density \(3r^2\) on \([0,1]\).
Take traces in the covariance identity for the first equality.
Jensen's inequality gives \(q\ge1\).

We need \(U\ge1/3\).  Let \(a\) be the distance from zero to a
supporting plane and \(Y\) the distance of \(X\) from that plane.
Then \(\E Y=a\) and \(\Var Y=1/5\).  On its support \([0,b]\)
the density \(f_Y\) has concave square root by Brunn--Minkowski.
Compare with the probability density
\[
              f_0(t)=\frac{3}{4a}(1-t/(4a))_+^2,\qquad t\ge0 ,
\]
of the same mean.  If \(b>4a\), the difference of square roots is
concave up to \(4a\) and positive there.  Thus \(f_Y-f_0\) can
change sign only from negative to positive, contradicting equal
mass and mean.  When \(b\le4a\), the positive set of the difference
is an interval up to endpoints.  If the densities differ, multiply
\(f_Y-f_0\) by the monic quadratic with zeros at the two ends of
that interval.  The integral is nonpositive and the constant and
linear terms cancel.  Hence \(\Var Y\le3a^2/5\), as is also true
for identical densities.  This gives \(a\ge1/\sqrt3\) in all
directions.

Let \(Z\) be the first coordinate of a uniform point in \(B\), with
density \(f(t)=3(1-t^2)/4\) on \([-1,1]\).  At \(s=\Prb(Z\ge t)\)
the body \(D_s(\mu_B)\) is the ball of radius
\[
 h(t)=\E[Z\ind_{\{Z\ge t\}}]=\frac3{16}(1-t^2)^2 .
\]
Indeed the upper tail gives the largest first moment of an
\(s\)-fraction in that direction, and rotations give all other
directions.  Put
\[
 W(t)=(1-t^2)^5\ind_{\{|t|\le1\}},\qquad
 I=\int_{-1}^1 W(t)h(t)\,dt,\qquad
 H(u)=\int_{-1}^1 W(t)\E(\sqrt u Z-t)_+\,dt .
\]
Here \(W\) is proportional to \(fh^2\).

\begin{lemma}\label{sp:ball-tangent}
In the normalization \eqref{sp:radial},
\[
       \left(\frac{\mathcal J(K)}{\mathcal J(B)}\right)^{1/4}
       \le1+\frac3{4I}\big(\E H(U)-H(1)\big).
\]
\end{lemma}

\begin{proof}
For \(\mu=(1-\lambda)\mu_B+\lambda\mu_K\), bound the support
of \(D_s(\mu)\) in direction \(v\) using the ball threshold \(t\).
The integral of \(v\cdot x-t\) against a mark of mass \(s\) is
at most the integral of its positive part against \(\mu\).
The support is therefore at most
\[
     h(t)+\lambda\big(\E(v\cdot X-t)_+-\E(Z-t)_+\big).
\]
Average over unit \(v\).  Conditional on \(\theta\) in the polar
representation of \(X\), the averaged \(v\cdot X\) has the law
of \(\rho(\theta)Z\), since \(r\) times an independent uniform
direction is uniform on \(B\).  Urysohn's inequality
\cite{Schneider} bounds \(|D_s(\mu)|\) by the volume of the ball
whose radius is the mean support.  Consequently
\[
 \mathcal J(\mu)\le 4|B|\int_{-1}^1
 \big[h(t)+\lambda\{\E(\sqrt U Z-t)_+-\E(Z-t)_+\}\big]^3 f(t)\,dt
\]
with \(U,Z\) independent.  There is equality at \(\lambda=0\).
The integral on the right is a polynomial in \(\lambda\).  Its
derivative at zero divided by its value there is
\(3(\E H(U)-H(1))/I\).  Concavity of \(\mathcal J^{1/4}\) gives the
result.
\end{proof}

\subsection{The loss at fixed covariance}

\begin{proposition}\label{prop:sp-inertia}
If \(V(K)\ge133/4\), then \(C_K(4)<D\).
\end{proposition}

\begin{proof}
Put \(L(u)=u^{-3/2}\).  We compare the errors in approximating
\(H\) and \(L\) by their tangents at 1.  For \(u>0\),
\[
 -H''(u)=\frac1{4u^{3/2}}\E\left[
 |Z|\left\{\int_0^{|Z|\sqrt u}W(t)\,dt-
          |Z|\sqrt u\,W(|Z|\sqrt u)\right\}\right].
\]
Indeed the even part of \(\int W(t)(z-t)_+\,dt\) has derivative
\(\int_0^z W(t)\,dt\), and \(Z\) is symmetric.  The expression
in braces is nonnegative and nondecreasing since \(W\) decreases
on the positive axis.  In particular \(H\) is concave.  Moreover
\(L''(u)=15u^{-7/2}/4\), so \(-H''/L''\) is nondecreasing.

For a differentiable function \(f\) set
\(E_f(u)=f(u)-f(1)-f'(1)(u-1)\).
The quotient \(E_{-H}(u)/E_L(u)\) is nondecreasing, with its
continuous value assigned at one.  Indeed, for \(u<1\) the quotient
of the first derivative differences is the average of
\(-H''/L''\) on \([u,1]\) with weight \(L''\).  This increases as
\(u\) increases.  The quotient of the remainders averages that
first quotient with weight \(L'(1)-L'(v)\) on the same interval.
For \(u>1\) the same argument uses \([1,u]\) and weight
\(L'(v)-L'(1)\).  Thus \eqref{sp:radial} and \(U\ge1/3\) give
\[
 H(1)-\E H(U)\ge b(q-1),\qquad
 b=\frac{H(1)-\tfrac23H'(1)-H(1/3)}{3\sqrt3-2}.
\]

For \(0\le u\le1\), integrating the even part twice and using
\(\E Z^{2j}=3/((2j+1)(2j+3))\) gives
\[
 H(u)=\frac1{12}+\frac u{10}-\frac{u^2}{28}
        +\frac{u^3}{63}-\frac{5u^4}{924}+\frac{u^5}{858}
        -\frac{u^6}{8580}.
\]
The constant is \(\int_0^1 tW(t)\,dt\). We obtain \(I=256/2145\) and \(H(1)=1024/6435\). Using \(H'(1)=3H(1)/8\) gives
\[
 \frac{3b}{4I}=
 \frac{(3/4)(1-77459/81648)}{3\sqrt3-2}>\frac3{250}.
\]
The ball value is \(C_B(4)=4\int_{-1}^1 h^3 f\,dt=9/715\).
By Lemma~\ref{sp:ball-tangent},
\begin{equation}\label{sp:volprice}
            C_K(4)\le\frac9{715}q\left(1-\frac3{250}(q-1)\right)^4.
\end{equation}
Under the volume assumption \(1\le q<2819/2000\), using
\(\pi<22/7\) and \(\sqrt5<22361/10000\).
The right side of \eqref{sp:volprice} is increasing up to this
endpoint.  Its value there is less than
\[
      \frac{11171}{642096}
      =\frac{13}{720}-\frac{(22/7)^2}{15015}<D .
\]
This proves the proposition.
\end{proof}

\section{Central symmetry and two quantitative extensions}\label{sec:sp-sym}

We next prove that each symmetry assumption in
Theorem~\ref{thm:other} implies the volume criterion.  Throughout
this section a body with identity covariance has \(V(K)=|K|\).

\subsection{A planar estimate}

For a centrally symmetric planar body \(A\) centered at zero and
\(Y\) uniform in \(A\), we use
\begin{equation}\label{sp:plane}
             \det\Cov Y\le |A|^2/144 ,
\end{equation}
the planar symmetric isotropic bound of Meckes
\cite[Corollary~2.10 of the preprint]{Meckes}.  Here is a direct proof.  Approximate
by centrally symmetric polygons.  If there are at least six vertices,
choose a pair \(v,-v\) and move \(v\) parallel to the line through
its two neighbours, moving \(-v\) by the opposite displacement.
Keep all other vertices fixed.  The remaining polygon has interior,
and the two triangles added to it have fixed bases and heights.
Hence the area stays constant on the interval of convexity with
this cyclic order.  This interval contains zero in its interior
and is bounded since the polygon contains a fixed disk and has
fixed area.  At each endpoint at least one vertex ceases to be
extreme, counting coincident vertices only once.

Transport uniform points by fixing the remaining polygon and
mapping the two triangles affinely, fixing their bases.  This
preserves area, and the displacements are parallel and linear in
the time parameter.  For two independent points \(Y,Y'\), the
determinant of their two moving vectors is affine in time.
Consequently \(2\det\Cov Y=\E\det[Y,Y']^2\) is convex along this
movement.  At one endpoint it cannot be smaller.  Iteration reduces
the bound to parallelograms, where a linear map to a square gives
equality.  Volume and the second moments pass to the limit.

\begin{lemma}\label{sp:long}
If \(K=-K\) has covariance \(I_3\) and \(R=\max_{x\in K}|x|\), then
\(|K|\ge40R/3\).
\end{lemma}

\begin{proof}
Project orthogonally along a radius of length \(R\) and let \(f\)
be the resulting probability density on the plane.  It is the
length of the corresponding chord divided by \(|K|\), hence even
and concave on its support, with covariance \(I_2\) and
\(f(0)=2R/|K|\).  For a unit vector \(u\) in the plane set
\[
          \rho_j(u)^j=\frac{j}{f(0)}
                 \int_0^\infty t^{j-1} f(tu)\,dt,\qquad j=2,4 .
\]
Denote by \(A_j\) the sets with these radial functions.  These
are Ball's bodies \cite{Ball}.

For completeness, convexity follows from log concavity of \(f\).
If \(x_0,x_1\) are boundary points, the integrals of
\(t^{j-1}f(tx_i)\) equal \(f(0)/j\).  For \(0<s<f(0)/j\) choose
\(r_i=r_i(s)\) giving partial integrals \(s\) up to \(r_i\).
Then \(r_i^j f(r_i x_i)r_i'/r_i=1\).  For positive
\(\lambda_0+\lambda_1=1\) put
\[
 x=\sum_i\lambda_i x_i,\qquad
 r^{-1}=\sum_i\lambda_i/r_i,\qquad a_i=\lambda_i r/r_i .
\]
The \(a_i\) sum to one, \(rx=\sum_i a_i r_i x_i\), and
\(r'/r=\sum_i a_i r_i'/r_i\).  Log concavity and the arithmetic
and geometric mean inequality yield
\[
 r^{j-1}f(rx)r'\ge
 r^j\prod_i \big(f(r_i x_i)r_i'/r_i\big)^{a_i}
 =\prod_i(a_i/\lambda_i)^{ja_i}\ge1,
\]
where the final inequality follows by applying the same mean
inequality to \(\lambda_i/a_i\).  Integration shows \(x\in A_j\).
The argument takes place on open rays of positive density and
requires no continuity at the end of a ray.  Continuity of the
radial functions follows by dominated convergence, since along
each direction only its last support point can be a discontinuity.

Polar integration gives \(|A_2|=1/f(0)\) and
\(\int_{A_4}xx^\top\,dx=I_2/f(0)\).  Applying \eqref{sp:plane}
to \(A_4\) gives
\[
                   |A_4|\ge\sqrt{12/f(0)} .
\]
On a fixed ray the function \(g_0(t)=f(tu)/f(0)\) starts at one
and is concave on its support \([0,b]\).  Compare it to
\(g_1(t)=(1-t/a)_+\), with \(a^2=3\rho_2(u)^2\), giving equal
integrals against \(t\,dt\).  Since \(g_0\) lies above the tent of
length \(b\), we have \(a\ge b\).  On \([0,b]\) the difference
\(g_0-g_1\) is concave and starts at zero, and beyond \(b\) it is
nonpositive.  Its only possible sign change is from positive to
negative.  Multiplication by \(t^2\) therefore gives
\[
        \rho_4(u)^4\le 4\int_0^\infty t^3g_1(t)\,dt
                       =a^4/5=9\rho_2(u)^4/5 .
\]
It follows that \(\sqrt{12/f(0)}\le |A_4|\le3/(\sqrt5 f(0))\).
Thus \(f(0)\le3/20\), giving the stated volume bound.
\end{proof}

\subsection{A lower bound for the symmetric volume}

\begin{lemma}\label{sp:central}
Every centrally symmetric convex body in \(\R^3\) has \(V(K)\ge104/3\).
\end{lemma}

\begin{proof}
Place the center at zero and normalize the covariance to \(I_3\).
If \(R\ge13/5\), Lemma~\ref{sp:long} suffices.  In the other case
we also use an inner radius bound.  The projection onto a line
has an even density with concave square root on its support
\([-a,a]\).  This density decreases on \([0,a]\).  By integrating
its superlevel intervals one sees that its variance is at most
\(a^2/3\), the variance of the uniform law on the whole interval.
Thus every support value is at least \(\sqrt3\), and the body
contains the ball of that radius.

With \(\theta\) distributed as in \eqref{sp:radial} in the present
normalization, \(U=\rho(\theta)^2\) now satisfies
\(3\le U\le169/25\) and \(\E U=5\).  The chord of \(x^{-3/2}\)
on this interval gives
\[
 \frac{4\pi}{3|K|}=\E U^{-3/2}
 \le \frac{22}{47}3^{-3/2}+\frac{25}{47}(5/13)^3
 <\frac{4\pi}{104},
\]
where \(\sqrt3>1.732\) and \(\pi>3.14\) suffice.
\end{proof}

\subsection{The choices of center}

Translate the proposed center \(o\) to zero and normalize the
\emph{uncentered} second moment of a uniform point \(X\) in \(K\)
to \(I_3\).  The two asymmetry conditions are unchanged.  If
\(m=\E X\), the covariance is \(I_3-mm^\top\), so
\begin{equation}\label{sp:raw}
                V(K)=|K|/\sqrt{1-|m|^2}\ge |K|.
\end{equation}
We use Lemma~\ref{sp:central} twice, with different symmetric
bodies for the two hypotheses.

First suppose \(-K\subset(13/12)K\).  For the opposite radii
\(\rho_+,\rho_-\) on a line put
\[
             t=\frac{\rho_+-\rho_-}{\rho_++\rho_-},
       \qquad r=\frac{2\rho_+\rho_-}{\rho_++\rho_-}.
\]
Then \(|t|\le1/25\) and \(\rho_\pm=r/(1\mp t)\).
The radius \(r\) defines a symmetric convex body \(S\) since its
gauge is the average of the gauges of \(K\) and \(-K\).
For \(j=3,5\) set \(F_j(t)=((1-t)^{-j}+(1+t)^{-j})/2\).
These functions are even and increase for \(t\ge0\) up to one.
Pairing opposite directions in the volume and moment integrals
gives, with \(A\) the covariance of the uniform law on \(S\),
\[
      |S|\le |K|,\qquad |K|I_3\preceq F_5(1/25)|S|A .
\]
Indeed the paired radial powers are multiplied by \(F_3(t)\) and
\(F_5(t)\), respectively, and the matrix factor in the latter is
positive semidefinite in each direction.  In particular
\(A\succeq F_5(1/25)^{-1}I_3\).  Hence
\[
        V(K)\ge |S|\ge\frac{104}{3}\sqrt{\det A}
            \ge\frac{104}{3}F_5(1/25)^{-3/2}>33.44.
\]

Next suppose \(\beta=|K\triangle(-K)|/(2|K|)\le1/150\).
The symmetric body \(S=K\cap(-K)\) has volume \((1-\beta)|K|\).
It has interior, so zero is interior to both \(S\) and \(K\).
We first show that \(|x|\le4\) on \(K\), allowing for \(m\ne0\).
For an interior \(x\), polar integration about \(x\) gives
\[
       X=(1-r)x+rY
\]
in distribution, where \(Y\) is the exit point on a random ray
and \(r\), independent of \(Y\), has density \(3r^2\) on \([0,1]\).
Thus \(\E Y=(4m-x)/3\).  Taking the covariance of the conditional
mean given \(r\), with \(\Var r=3/80\), yields
\[
      I_3-mm^\top\succeq (x-m)(x-m)^\top/15.
\]
This extends to boundary points.  For \(x\ne0\), put \(t=m\cdot x/|x|\).
Then \(|x|\le t+\sqrt{15}\sqrt{1-t^2}\le4\).

Write \(M=\E[XX^\top\ind_{\{X\notin S\}}]\).  This positive
semidefinite matrix has trace at most \(16\beta\).  The covariance
on \(S\) is \((I_3-M)/(1-\beta)\).  Multiplying \(1-\lambda_i\)
over the eigenvalues of \(M\) gives
\(\det(I_3-M)\ge1-\operatorname{tr}M\).  Therefore
\[
 V(K)\ge\frac{|S|}{1-\beta}
       \ge\frac{104}{3}\frac{\sqrt{1-16\beta}}{(1-\beta)^{5/2}}
       >33.31.
\]
The middle expression decreases on \([0,1/150]\) by logarithmic
differentiation.  Both numerical comparisons follow by squaring
positive rational bounds.  Each exceeds \(133/4\), so
Proposition~\ref{prop:sp-inertia} and \eqref{eq:five} prove the first
two assertions of Theorem~\ref{thm:other}.

\section{Bodies filling most of a tetrahedron}\label{sec:sp-near}

We prove the last assertion of Theorem~\ref{thm:other}.  Take a
minimum-volume tetrahedron \(T\) containing \(K\).  Then
\(p=1-|K|/|T|\le1/75\), and \(p>0\) unless \(K=T\).
For \(X\) uniform in the missing part, \eqref{eq:sp-tangent} reduces
the problem to proving
\begin{equation}\label{sp:target}
        \E g(X)>\mathcal B(p)=\frac{1-(1-p)^{5/4}}p,\qquad
        \mathcal B(p)\le\frac54-\frac5{32}p .
\end{equation}
The last bound follows by integrating the second derivative of
\((1-p)^{5/4}\), which is at least \(5/16\).

The constant \(5/4\) is the mean of \(g\) on each facet of \(T\).
Indeed, remove a parallel slab of mass \(p\) at that facet. The
remaining tetrahedron is homothetic to \(T\), so its fourfold
volume integral for the restricted measure is
\((1-p)^5\mathcal J(T)\). Expanding that integral in the removed
measure gives \(\mathcal J(T)(1-4p\,\E g(X)+O(p^2))\), since the
volume integrand is bounded. The uniform law of the slab converges
to area measure normalized on the facet. Comparing the linear
terms gives the assertion.

A pointwise lower bound on \(g\) need not suffice near a facet
centroid.  Two geometric restrictions on the missing region
help us average it.  A halfspace through any point separated
from \(K\) can cut off that point at cost at most \(p\).  Also,
each facet centroid belongs to \(K\).  This makes a certain
quotient of the radial loss nondecreasing along rays in a facet.
We first give a quantitative bound for the halfspace restriction.

\subsection{Depth in barycentric coordinates}

\begin{lemma}\label{sp:depth}
Let \(u\le v\le w\le z\) be the increasing rearrangement of the
barycentric coordinates of \(x\) in a tetrahedron.  Any closed
halfspace containing \(x\) occupies at least a fraction
\(24uvw\) of the tetrahedron.
\end{lemma}

\begin{proof}
Assume \(x\) is interior, the boundary case being immediate.
Minimize the fraction over planes through \(x\) and choices of
side.  A minimum exists by compactness and continuity.  The
section of the tetrahedron by a minimizing plane has centroid
\(x\).  Indeed, rotating the plane about \(x\) gives any linear
normal speed in the plane coordinates centered at \(x\).  The
volume derivative is its integral over the section.  This follows
by integrating along lines normal to the initial plane.  The
difference quotients of the cut lengths are uniformly bounded
on a fixed disk, and the boundary of the section has area zero.
Stationarity therefore gives the centroid assertion.

Subtract the smallest of the cutting functional's vertex values
and rescale the threshold to one.  The cut takes the form
\[
       c_1 X_1+c_2 X_2+c_3 X_3\le1,\qquad
       c_1\ge c_2\ge c_3\ge0,\qquad c_1>1 ,
\]
in uniform barycentric coordinates.  We can pair \(c_1,c_2,c_3,0\)
with \(u,v,w,z\) respectively.  The rearrangement inequality makes
the value at \(x\) at most one in this order.  If it were smaller,
we could decrease the threshold to that value and strictly reduce
the volume, contradicting minimality.  The reordered cut is thus
also minimizing and has the same centroid property.

If \(c_3\ge1\), the fraction is \(1/(c_1c_2c_3)\ge27uvw\) by
the arithmetic and geometric mean inequality.  If \(c_2\le1\),
the complementary cut is a corner tetrahedron.  Its three
edge fractions from the first vertex are \(3v,3w,3z\) by the
section centroid formula, including a fraction one if the
plane goes through a vertex.  The retained fraction is at least
\(1-(1-u)^3\ge 3u(1-u)^2\).  This suffices because
\(vw\le(1-u)^2/9\), using \(w\le z\).

It remains to consider \(c_2>1>c_3\).  Put \(a=1/c_1,\ b=1/c_2\)
and \(c=c_3\).  The fraction is
\begin{equation}\label{sp:two}
 \frac{ab}{c}\left(1-\frac{(1-c)^3}{(1-ca)(1-cb)}\right)
 =ab\frac{3-3c+c^2-a-b+abc}{(1-ca)(1-cb)} .
\end{equation}
For \(c>0\) the first simplex before subtraction allows
\(X_1+X_2+X_3>1\).  In the excess part use coordinates
\(X_1,X_2,X_1+X_2+X_3-1\).  Its intercept inequality has
coefficients \(1/a-c,1/b-c,c\) and threshold \(1-c\), giving
the subtracted volume.  At \(c=0\) use the second expression by
continuity.

Write \(u=at(1-cw),\ v=b(1-t)(1-cw)\) by the cut equation, and put
\(s=at+b(1-t),\ h=2-cs\).  Since \(z\ge w\), we have
\(hw\le1-s\).  Thus \(w=\xi(1-s)/h\) with \(\xi\in[0,1]\).
After cancelling \(ab\) the desired bound in \eqref{sp:two}
is the nonnegativity of
\begin{align*}
 P={}&(3-3c+c^2-a-b+abc)h^3\\
     &-24t(1-t)\xi(1-s)(h-c\xi(1-s))^2(1-ca)(1-cb).
\end{align*}
Here is a finite coefficient check on the full unit cube.
For \(\epsilon=0,1\), substitute \(t=(y+\epsilon)/2\) into
\(32P\), obtaining a polynomial \(P_\epsilon\) in
\(x=(a,b,c,y,\xi)\) with degree bounds \(n=(4,4,5,5,3)\).
For each \(0\le i\le n\) componentwise, form
\[
  \sum_{j\le i}[x^j]P_\epsilon
        \prod_{\nu=1}^5\binom{n_\nu-j_\nu}{i_\nu-j_\nu}.
\]
In each half the 3600 integers have minimum zero and maximum
\(1277568\), with 3346 positive.  This formula is directly
reproducible by expanding each monomial after multiplying by
\(\prod_\nu(x_\nu+1-x_\nu)^{n_\nu-j_\nu}\).  The numbers are the
coefficients in the nonnegative basis
\(\prod_\nu x_\nu^{i_\nu}(1-x_\nu)^{n_\nu-i_\nu}\).
\end{proof}

The constant in the lemma cannot increase.  At the point
\((t,t,1/2-t,1/2-t)\), for small positive \(t\), the cut
\(X_1+X_2\le2t\) occupies \(12t^2-16t^3\), by integrating the
density \(6s(1-s)\) of the sum.  Division by \(t^2(1/2-t)\)
gives the limit 24.

\subsection{Rays from facet centroids}

Each facet centroid of \(T\) belongs to \(K\).  Otherwise on that
facet there is an affine function positive on the contact set with
\(K\) and negative at the centroid, by strict separation.  If there
are no contacts take a negative constant.  Extend the function
constantly along the facet normal and move the plane outward by a
small positive multiple of this function.  This preserves containment
by the strict sign near all contacts and compactness away from them.
The volume derivative is the facet integral of the function, by
normal-line integration as in Lemma~\ref{sp:depth}.  That integral
is negative since the function is affine.  This contradicts
minimality.  The four facet centroids enclose the centroid
\(G=(1,1,1,1)/4\) in their interior, so \(G\in\operatorname{int}K\).

A uniform point of \(T\) can be sampled as \(G+r(Y-G)\), with
\(Y\) uniform on a uniformly chosen facet and \(r\) independent
with density \(3r^2\) on \([0,1]\).  This follows by decomposing
\(T\) into four equal pyramids.  At a facet point \(Y\) write
\[
  1+k(Y)=\inf\{t>0:Y-G\in t(K-G)\},\qquad h=\frac1{1+k(Y)} .
\]
The function \(k\) is nonnegative and convex on each facet and
vanishes at its centroid.  The missing region corresponds to
\(h<r\le1\).  For a constant \(c\) define
\begin{align*}
 J_c(Y,k)&=\frac1k\int_h^1 [g(G+r(Y-G))-c]r^2\,dr,\\
 B_0(h)&=\frac{h(1+h+h^2)}3,\qquad
 L(h)=\frac{3(1+h)(1+h^2)}{4(1+h+h^2)} .
\end{align*}
At \(k=0\) take the continuous limit.  The integral of \(r^2/k\)
on \([h,1]\) is \(B_0(h)\), and the corresponding mean radius is
\(L(h)\).  Both increase with \(h\).  Jensen's inequality gives
\begin{equation}\label{sp:rayavg}
 J_c(Y,k)\ge B_0(h)\big[g(G+L(h)(Y-G))-c\big].
\end{equation}

In increasing coordinate order the endpoint is
\[
 Y(R,U)=\left(0,\frac{1-R}{3},\frac{1-R}{3}+\frac{R(1-U)}2,
                            \frac{1-R}{3}+\frac{R(1+U)}2\right).
\]
Here \(R,U\) are independent with respective densities \(2R,1\)
on \([0,1]\), and the permutation is independent and uniform.
Indeed, decompose each triangular facet from its centroid into
three equal triangles, and sort the two coordinates of the uniform
point on the opposite edge.  For each fixed permutation \(\tau\)
and \(U\), the slope
\[
            s(R)=k(\tau Y(R,U))/R,\qquad 0<R\le1 ,
\]
is nondecreasing by convexity and the zero intercept at the facet
centroid.

Write \(\mathcal D(x)=24x_{(1)}x_{(2)}x_{(3)}\) in increasing
coordinate order.  For \(k>0\), points beyond the exit radius are
strictly separable from \(K\).  Apply Lemma~\ref{sp:depth} to a
separating halfspace through each such point and pass to the limit.
This gives
\begin{equation}\label{sp:exit}
          \mathcal D(G+h(Y-G))\le p .
\end{equation}
For \(k=0\) the left side vanishes.  At a radius at most \(1/2\)
each coordinate is at least \(1/8\), so the depth bound would be
at least \(24/8^3>1/75\).  Thus \(h>1/2,\ k<1\), and in
particular \(0\le s(R)\le s(1)<1\).

For \(x=G+r(Y(R,U)-G)\), each increase in \(R,U\) or \(r\)
makes \(g(x)\) nondecreasing and \(\mathcal D(x)\) nonincreasing.
Indeed, decreasing \(r\) mixes \(x\) with its permutation average
\(G\).  Decreasing \(R\) similarly averages the final three
coordinates, and decreasing \(U\) averages the last two.  Apply
convexity and symmetry of \(g\).  For the reverse direction use
concavity and symmetry of \(\log(\mathcal D/24)\), the minimum
of the sums of three coordinate logarithms in the interior, and
pass to the boundary by continuity.

\begin{lemma}\label{sp:floor}
Divide \(U\) into \(n\) equal intervals indexed by \(0\le j<n\).
Suppose \(a_j\) is nondecreasing with positive mean \(\bar a\)
and, for every permutation and each \(U\) in interval \(j\),
\begin{equation}\label{sp:rayfloor}
 \int_0^1 R^2 s(R)\big[J_c(\tau Y(R,U),Rs(R))-a_j\big]\,dR\ge0 .
\end{equation}
Then the missing-region average satisfies \(\E g(X)\ge c+\bar a\).
\end{lemma}

\begin{proof}
Integrating \eqref{sp:rayfloor} in \(U\) and averaging over
permutations gives \(\E[kJ_c]\ge\E[k a_j]\), since \(k=Rs(R)\)
and the density of \(R\) is \(2R\).  For each \(R\), the permutation
average of \(k\) increases weakly in \(U\).  Indeed average first
over the transposition of the last two coordinates before applying
\(\tau\).  Both endpoints are in the same facet, and their average
value of \(k\) is even and convex in \(U\).  Two nondecreasing
functions on an interval have nonnegative covariance, by integrating
the product of their differences at two independent points.
Consequently \(\E[k a_j]\ge\bar a\,\E k\).  Finally,
\[
  3\E[kJ_c]=p(\E g(X)-c),\qquad p=\E(1-h^3)\le3\E k .
\]
Positivity of \(\bar a\) gives the result.
\end{proof}

\subsection{A finite test of all nondecreasing slopes}

Use \(n\) equal intervals also for \(R\).  Write
\([R_0,R_1]=[i/n,(i+1)/n]\) and
\([U_0,U_1]=[j/n,(j+1)/n]\).  Take slope nodes
\(\sigma_l=(l/m)^2,\ 0\le l\le m\).  For node \(l\) use its two
neighbours \(\sigma_-,\sigma_+\), repeating an endpoint if
necessary.  For \(\sigma_-\le s(R)\le\sigma_+\), we have
\[
       h_-=(1+R_1\sigma_+)^{-1}\le h\le
       h_+=(1+R_0\sigma_-)^{-1}.
\]
Use a lower bound for \(g\) at the point
\begin{equation}\label{sp:lowercorner}
       G+L(h_-)(Y(R_0,U_0)-G).
\end{equation}
Subtract \(c\) and multiply by whichever of \(B_0(h_-),B_0(h_+)\)
gives the smaller value.  By the monotonicities above and
\eqref{sp:rayavg}, the result, rounded down, gives a lower bound
\(J_{ilj}\) for \(J_c\) throughout the indicated ranges.  Use the
larger factor for a negative difference.

For an upper bound \(p_0\) on \(p\), impose a second test.  A node
at cell \(i,j\) is allowed only if at each radial right endpoint
\(R'\ge R_1\) the inequality
\begin{equation}\label{sp:future}
 \mathcal D\left(G+\frac{Y(R',U_1)-G}{1+R'\sigma_-}\right)\le p_0
\end{equation}
holds, or passes with the lower estimate on the left specified
below.  If the slope at any \(R\) in our interval lies in
\([\sigma_-,\sigma_+]\), this node must pass the test.  Indeed,
\(s(R')\ge\sigma_-\), so the radius tested is at least the actual
exit radius there.  Using \(U_1\) can only decrease the depth
bound, and \eqref{sp:exit} applies.

For fixed \(j\) and a proposed \(a\), start with \(P_{-1,l}=0\)
for all \(l\) and compute
\begin{equation}\label{sp:dp}
   P_{i,l}=\min_{\substack{0\le t\le l\\t\ {\rm allowed\ at}\ i,j}}
       \big\{P_{i-1,t}+((i+1)^3-i^3)t^2(J_{itj}-a)\big\}.
\end{equation}
The all-zero path is allowed, since at node zero the test point
is on a facet.  Thus \(P_{i,l}\le0\).  The recurrence minimizes
the cumulative cost over nondecreasing paths whose final index
is at most \(l\).  Compute it in order of increasing \(l\), keeping
the running minimum.

\begin{lemma}\label{sp:round}
If \(P_{n-1,m}=0\), then \eqref{sp:rayfloor} holds with \(a_j=a\)
on interval \(j\).
\end{lemma}

\begin{proof}
Fix \(U,\tau\) and any one radius in each radial cell.  Round
its slope \(s\in[\sigma_l,\sigma_{l+1}]\) to \(\sigma_{l+1}\)
with probability \((s-\sigma_l)/(\sigma_{l+1}-\sigma_l)\) and
to \(\sigma_l\) otherwise.  Use the same uniform number for every
cell, rounding up when it lies below the indicated probability.
The rounded value is then nondecreasing in the input slope.  Both
neighbours are allowed by \eqref{sp:future}.  Each outcome gives
a path tested in \eqref{sp:dp}, with nonnegative total cost.

If the rounded index is \(t\), then \(J_{itj}\le J_c\)
holds for either choice of \(t\), and \(\E\sigma_t=s\).  Thus
\[
      \E[\sigma_t(J_{itj}-a)]\le s(J_c-a).
\]
The factor \(\sigma_t\) belongs inside the interpolation, regardless
of the sign of the cost.  Divide the path inequality by \(m^2\)
and average over the rounding.  Finally average the radius in each
cell with density proportional to \(R^2\).  Its unnormalized mass
is \(((i+1)^3-i^3)/(3n^3)\), so division by \(3n^3\) gives
\eqref{sp:rayfloor}.
\end{proof}

\subsection{Reproducing the lower bounds on \(g\)}\label{sec:sp-nodes}

Fix a barycentric vector \(x\). Expanding the determinant in
\eqref{eq:sp-pin} along \(x\) writes it as \(x\cdot n\), where
the four signed cofactors form a normal \(n\) to the three random
columns. Their entries are positive, so almost surely \(n\) has
both signs. Up to a global sign and coordinate permutations its
direction has either one isolated sign or two entries of each sign.
In each case three parameters \((u,v,s)\in(0,1)^3\) describe the
direction by a vector \(h\). The positive weight \(W\) absorbs the
scale of the normal and the change of variables, giving
\begin{equation}\label{sp:cofactor-charts}
 g(x)=\frac{3}{8D}\sum_{\text{charts and orders}}
             \int_{[0,1]^3} W\,|h\cdot x|\,du\,dv\,ds .
\end{equation}
For an isolated sign take \(h=(-uvs,(1-u)vs,u(1-v)s,uv(1-s))\)
and \(W=u^2v^2s^2\). For two signs of each kind take
\(h=(1,a,-b,-c)\) with \(b\ge c\). Assign the ordered magnitudes
\(u,uv,uvs\) to \(a,b,c\) in each of the three possible ways. Put
\[
 p=\frac{b}{(1+b)(1+c)(a+b)},\qquad
 q=\frac{ac}{(1+c)(a+b)(a+c)},\qquad L=p+q .
\]
Let \(p',q'\) be the same expressions with \(b,c\) exchanged. Then
\(W=u^2vL(L^4-4pqp'q')\).

Divide each axis into 8 equal intervals, or 16 for an isolated
sign. For each resulting box \(E\) take the vector
\[
          v_E=\frac3{8D}\int_E W h\,du\,dv\,ds .
\]
By the triangle inequality, \(\sum_E|v_E\cdot x|\le g(x)\),
where the sum includes all charts and orders. At a trial point
\(x_0\), choosing \(\epsilon_E=\operatorname{sgn}(v_E\cdot x_0)\)
therefore gives a linear lower bound
\(x\mapsto(\sum_E\epsilon_E v_E)\cdot x\) for every \(x\).
It agrees with the finite sum at \(x_0\). We now enclose these
vectors by rational arithmetic, storing integers \(z\) in units of
\(10^{-11}\).

\begin{enumerate}
\item For the isolated sign use
the displayed \(W,h\) and integrate each component of \(Wh\)
exactly. The only moments needed
on interval \(i\) are
\(((i+1)^k-i^k)/(k\,16^k)\) for \(k=3,4\).
\item For each of the three balanced charts use a product rule
for the mean on the box.  On a unit interval take the following
node and weight numerators, both with denominator \(10^{14}\),
and include the reflections \(1-x\) with the same weights.
\[
 \begin{array}{rr}
   \text{node}&\text{weight}\\ \hline
   921968287664&2358766819326\\
   4794137181476&5346966299766\\
   11504866290285&8003916427167\\
   20634102285669&10158371336153\\
   31608425050091&11674626826918\\
   43738329574427&12457352290670
 \end{array}
\]
Map each node \(x\) to \((i+x)/8\) on interval \(i\).
At each triple of nodes round \(W\) times the three weights
down to a multiple of \(10^{-45}\), then multiply by \(h\).
Sum these vectors and divide by \(8^3\).
\item In both cases multiply by \(3/(8D)\) using
\(3.1415926535897\) for \(\pi\) in \(D\), multiply by \(10^{11}\),
and take the floor of each component, including negative entries.
Use all four cyclic shifts for the isolated sign, and all 24
permutations for each balanced chart, retaining multiplicities.
\end{enumerate}

For the error bound, the maximum discrepancy over \(0\le j\le23\)
between \(\sum_x w_x(2x-1)^j\) and
\(\ind_{\{j\ {\rm even}\}}/(j+1)\) is below \(8.761\cdot10^{-15}\)
by integer substitution. To bound the quadrature error, express
\(h\) on each box by trilinear interpolation from its eight corners.
Each corner weight integrates \(W\) times a nonnegative basis
function. Expand the two terms of \(W\) separately into positive
terms. In one centered coordinate \(|\xi|\le1\), each integrand
then has a numerator of degree at most seven and at most fifteen
reciprocal factors \((1+\beta\xi)^{-1}\), \(0\le\beta\le1/17\),
up to a positive constant. Truncating their product at degree
sixteen leaves a polynomial integrand of degree at most 23. Its
relative truncation error is bounded by
\begin{equation}\label{sp:reciprocal-tail}
 \eta=(1+\kappa)^{15}\sum_{j=17}^{\infty}\binom{14+j}{j}\kappa^j
      <10^{-12},\qquad \kappa=1/17 .
\end{equation}
Indeed the binomial series bounds the absolute coefficient tail,
and the reciprocal product is at least \((1+\kappa)^{-15}\).
With \(\delta\) the moment discrepancy, the relative one-axis error
is at most
\begin{equation}\label{eq:angular-axis-error}
 e_1=\frac{2\eta+100\delta((1+\kappa)/(1-\kappa))^{15}}{1-\eta}.
\end{equation}
The product rule propagates this bound through three axes by
positivity. Since \(p+q=p'+q'=L\), the subtracted term in \(W\)
is at most one quarter of the first. Thus the relative error in
each corner weight is at most
\(\tfrac53((1+e_1)^3-1)<10^{-10}\).
Section~\ref{sec:angular} derives the chart densities and the
one-axis estimate. In a balanced chart the corner normals have infinity
norm one and first coordinate one.  Thus the absolute error in
each component of the integrated vector is bounded by \(10^{-10}\)
times its first component, even if a component is near zero.
Each sum of rounded scalar weights before division by \(8^3\)
exceeds \(10^{-17}\), as checked in the loop.  The rounding cost
of at most \(12^3\,10^{-45}\) is therefore negligible.  The
enclosure \(3.1415926535897<\pi<3.1415926535898\) follows, for
example, by bounding each arctangent in Machin's formula between
its first twelve and thirteen alternating terms.  Including the
common multiplier, the infinity norm error for each vector before
the last flooring is below \(10^{-9}\) times its true infinity
norm.

There are \(4\cdot16^3+72\cdot8^3=53248\) integer vectors.
A check on their magnitudes is
\(\sum_z\|z\|_\infty=425567130284\).
Consequently the sum of the true vector norms is at most
\((425567130284+53248)10^{-11}/(1-10^{-9})<5\).
The accumulated error on a probability vector is below
\(5\cdot10^{-9}+53248\cdot10^{-11}<2\cdot10^{-6}\).
In particular each signed sum of the integer vectors, divided by
\(10^{11}\), is a linear lower bound for \(g\) up to
\(2\cdot10^{-6}\).  We may also permute its coordinates by
symmetry of \(g\).

For \(r,u,t\in[0,1]\) write
\(X(r,u,t)=G+t(Y(r,u)-G)\).  Construct a list \(\mathcal A\) of
integer vectors by taking the trial points
\[
 \begin{gathered}
 x=X(i/24,j/24,k/24),\quad 0\le i\le24,\quad j=0,2,\ldots,24,\\
 k\in\{0,8,14,17,19,20,21,22,23,24\}.
 \end{gathered}
\]
For each \(x\) take \(\sum_z\operatorname{sgn}(z\cdot x)z\),
with sign zero at zero, and sort its four entries in increasing
order.  Remove duplicate vectors and order the list lexicographically.
This gives 2818 vectors, with maximum one-norm \(484403163872\).
For every \(\ell\in10^{-11}\mathcal A\) and every probability
vector \(x\), we have
\begin{equation}\label{sp:support}
                  g(x)\ge\ell\cdot x-2\cdot10^{-6}.
\end{equation}
Only the signs have used the trial points, so no approximation of
an optimizer is required.

\subsection{Checking the three ranges}

For clarity let \(\lfloor x\rfloor_b=\lfloor bx\rfloor/b\),
\(\lceil x\rceil_b=-\lfloor-x\rfloor_b\), and take
\(Q=10^6,\ V_0=10^5\).  The following table gives the parameters,
the constant \(c\) in \eqref{sp:rayavg} and the final sums.  The
upper endpoint in each row is \(p_0\).
\begin{equation}\label{sp:outcomes}
 \begin{array}{c|rrrc}
  p& n&m&c&\sum_j V_0 a_j\\ \hline
  (0,1/100]      &144&128&1.250000&88844\\
  {}[1/100,1/80]   &336&304&1.248500&72632\\
  {}[1/80,1/75]    &448&392&1.248050&14951
 \end{array}
\end{equation}
Here are the steps to reproduce each row.

\begin{enumerate}
\item At \(i,j,l\) form \(h_-,h_+\) as above, and set
\(t=\lfloor L(h_-)\rfloor_Q\).  To choose a support in
\eqref{sp:support}, maximize the scalar product with
\[
       X\big(\lfloor R_0\rfloor_{48},\lfloor U_0\rfloor_{48},
                                  \lfloor t\rfloor_{48}\big)
\]
over \(10^{-11}\mathcal A\), taking the first maximum in the list.
One can tabulate these choices once.  At the actual corner, put
\(Y_0=Y(R_0,U_0)\) and evaluate
\[
 z=\lfloor\ell\cdot G\rfloor_Q+
       \left\lfloor t\,\lfloor\ell\cdot(Y_0-G)\rfloor_Q\right\rfloor_Q
        -2/Q .
\]
The coefficient of \(t\) before rounding is nonnegative since
\(\ell,Y_0\) are similarly ordered and \(G\) is the permutation
average of \(Y_0\).  Thus this rounds the bound at
\eqref{sp:lowercorner} down.  With \(d_0=\max(0,\min(3,z))-c\),
use
\[
 J_{ilj}=\left\lfloor
 \min\big\{d_0\lfloor B_0(h_-)\rfloor_Q,\,
           d_0\lceil B_0(h_+)\rceil_Q\big\}\right\rfloor_{V_0}.
\]
Clipping at zero uses \(g\ge0\), and clipping above can only weaken
a lower bound.
\item At each radial right endpoint \(R'\) round
\((1+R'\sigma_-)^{-1}\) \emph{up} at scale \(Q\) before computing
the point in \eqref{sp:future}.  This decreases the depth bound.
Round the first three coordinates of that point down at scale
\(V_0\) before taking 24 times their product.  For each \(j,l\)
take the running maximum of these products starting from the
last radial cell and working backwards.  Allow the node at \(i\)
if that maximum at \(i\) is at most \(p_0\).
\item For each angular cell \(j\) find the largest integer
\(b_j\in[-V_0/2,V_0/2]\) for which \eqref{sp:dp} with
\(a=b_j/V_0\) has final value zero.  Use binary search, since
each path cost is nonincreasing in \(a\).  To use integers in the
recurrence replace \(J_{itj}-a\) by \(V_0 J_{itj}-b_j\).
At the selected value the final minimum is zero and at the next
integer it is negative in every column.  Finally take
\(V_0 a_j=\min_{r\ge j}b_r\), with the minimum over angular
cells.  These floors are nondecreasing and still pass the test.
\end{enumerate}

All operations can use unrestricted integers and rational division.
For a fixed-width implementation, the trial coordinates before
taking signs have common denominator \(12\cdot24^3\) and the
support-selection coordinates have denominator \(12\cdot48^3\).
The denominator of \(Y_0\) divides \(12n^2\).  Dot products of
their numerators with the integer vectors are bounded in absolute
value by \(5\cdot10^{11}\) times the respective denominators.
Compute the factors \(B_0,L\) with unrestricted integers before
rounding them.  The depth test uses products bounded by
\(24 V_0^3/p_0\).  Since \(|J_{ilj}|\le2\), the absolute cost of
any path after integer scaling is at most \(3V_0 n^3m^2\).
These bounds fit signed 64-bit integers in all rows.

The \href{https://github.com/michaeliu4/sylvester-verification/tree/20184fe0734389a69a51f84454eb832f46ec5438/near-tetrahedron}{near-tetrahedron verifier}
reconstructs the depth polynomials and the three integer sums
in \eqref{sp:outcomes} from the formulas above.

The mean \(\bar a\) in each row of \eqref{sp:outcomes} is its last
entry divided by \(nV_0\), hence positive.  By Lemmas~\ref{sp:round}
and~\ref{sp:floor}, the mean of \(g\) on the missing part exceeds
\(c\).  In each row \(c\ge5/4-5p/32\), as seen at its left endpoint.
This proves \eqref{sp:target} and hence \(C_K(4)<D\).
Equation~\eqref{eq:five} completes the proof of
Theorem~\ref{thm:other}.

\section{A motion of one vertex}\label{sec:slide}
For this section fix \(N\ge4\). More generally than needed below, a maximizer of \(C_K(N)\) among polytopes with at most six vertices must be a tetrahedron or a combinatorial triangular prism. This statement also holds for the expectation of any real power \(k\ge1\) of the random volume fraction. The motion uses the convexity of random volumes along parallel chords \cite{CCG}. We give the strictness argument since the competing polytopes may have coplanar faces after a vertex is removed.
\begin{lemma}\label{lem:slide}
Let \(v\) be a vertex of \(P\) and let the convex hull \(Q\) of the remaining vertices have interior. Take all facets of \(Q\) whose closed exterior halfspace contains \(v\). If their normals fail to span \(\R^3\), then \(P\) does not maximize the expected \(k\)-th power in its vertex-bounded class.
\end{lemma}
\begin{proof}
Move \(v\) to \(v+tu\) in a nonzero direction parallel to all those facets. On a short symmetric interval about zero all strict signs at facet planes persist and all equalities continue to hold. Attach to \(Q\) the pyramids over its strictly visible facets. Their interiors are disjoint by projection from the moving vertex. Leave \(Q\) fixed and map each original pyramid affinely to the moving pyramid by fixing its base. The height of each pyramid stays fixed. This piecewise affine map preserves volume and has the form \(x\mapsto x+t f(x)u\), with \(f\) the barycentric apex coefficient on each pyramid.

The projected sample on \(u^\perp\) is fixed. At any point of its convex hull the upper height is a maximum of affine functions of \(t\), one for each barycentric representation by the projected sample. The lower height is their minimum. Integrating the difference gives a convex function, which stays convex on taking the \(k\)-th power. The denominator is constant.

Choose an interior point of a visible pyramid and a plane through it transverse to \(u\) and meeting \(\operatorname{int}Q\). Such a plane exists by choosing a point of \(\operatorname{int}Q\) off the line through the first point parallel to \(u\). Take three noncollinear points and all remaining marks in this plane in \(\operatorname{int}Q\). Their hull with the moving point has zero volume at time zero and positive volume at both endpoints. Strictness of the midpoint inequality persists in an open set of configurations by continuity in the interiors of the cells. This set has positive probability. At least one of the two endpoints has strictly greater expected value.
\end{proof}

If \(v\) has degree \(j\), at most \(j-2\) facets of \(Q\) are strictly visible. Every vertex \(w\) of such a facet is a neighbor of \(v\) in \(P\): interpolate a strictly exposing normal for \(w\) towards the visible facet normal until \(v\) first ties \(w\). All other vertices of \(Q\) still lie strictly below. Project the strictly visible facets from \(v\) onto a plane cutting its tangent cone in a \(j\)-gon. Their interiors project disjointly and each projected vertex is a corner of the polygon. Triangulate the resulting polygons and extend the noncrossing diagonals to a full triangulation. There are at most \(j-2\) triangles. A plane containing \(v\) that supports a facet of \(Q\) gives a nontriangular facet of \(P\) through \(v\). Thus the lemma applies to a degree-three vertex with at most one incident nontriangle and to a degree-four vertex incident only to triangles. If deleting \(v\) destroys the interior, \(P\) is a pyramid with apex \(v\); for a pyramid with at least five vertices a base vertex satisfies the lemma.

A maximizer exists. Normalize a largest inscribed tetrahedron to a fixed tetrahedron. Replacing one of its vertices by any point of \(P\) bounds the absolute value of each barycentric coordinate by one. A subsequence of the bounded ordered lists of vertices, padded by repetitions, has a limiting polytope containing the fixed tetrahedron. Its uniform measure and the expected normalized volume moments converge by dominated convergence off the boundary.

Write \(v,e,f\) for the face counts. Euler's relation gives \(e=v+f-2\), \(3v\le2e\), and the sum of the face sizes minus three per face is \(2v-4-f\). For five vertices there is either a quadrilateral pyramid or a simplicial body with a degree-three vertex. Both admit the motion. For six vertices one has \(5\le f\le8\). If \(f=8\), all faces are triangles and some vertex has degree at most four. If \(f=7\), there is one quadrilateral and the degree sum is 22, so some vertex has degree three. If \(f=6\), at least four vertices have degree three and at most two faces are nontriangular. Two distinct faces share at most two vertices. Some degree-three vertex therefore meets at most one nontriangle. The only remaining possibility has \(f=5\) and is simple. Its dual is simplicial with five vertices and nine edges, hence is the triangular bipyramid: the two nonadjacent vertices have the same three neighbors and lie on opposite sides of their triangle. The original polytope is a triangular prism. It will suffice to treat five facets to finish Theorem~\ref{thm:finite}.

\section{Five supporting planes}\label{sec:facets}
A three-dimensional polytope with four facets is a tetrahedron. Suppose five affine inequalities give five distinct facets. Multiply their nonnegative slack functions by strictly positive constants so that the sum is one. Indeed the inward normals contain zero in the interior of their convex hull since a separating direction otherwise gives a recession ray. They admit a positive dependence using all five normals by averaging the representations that give each chosen normal positive weight. Normalize the resulting positive constant by evaluating at an interior point.

The slack map is injective because the normals span. Its image is exactly the nonnegative part of an affine three-plane in the hyperplane of sum one. The additional relation can be written homogeneously. It must have both signs and at least two nonzero coefficients of each sign, since with a single coefficient of one sign the corresponding inequality is redundant. By reversing signs if needed and rescaling the four or five coordinates of nonzero coefficient, we obtain
\[
 X_1+X_2=\sum_j Y_j,\qquad p_1X_1+p_2X_2+\sum_j q_jY_j+Z=1,
\]
all variables nonnegative, with \(0<p_1\le p_2\), \(0<q_1\le q_2\le\cdots\). Either there are three \(Y\)'s and \(Z\) is absent, or two \(Y\)'s and the one zero coefficient contributes \(Z\).

If \(p_1<p_2\), eliminate \(X_1,X_2\) and use \(u_j=(p_1+q_j)Y_j\), with \(u_3=Z\) when present. The body becomes
\[
        u\ge0,\qquad \sum u_i\le1,\qquad u_1/a+u_2/b+u_3/c\ge1,
\]
where the intercepts \((a,b,c)\) are \((p_1+q_j)/(p_2+q_j)\), taking \(c=1\) for \(Z\). Thus \(0<a\le b\le c\le1,\ b<1\). Put \(x=(1-b)/(1-a), y=(1-c)/(1-a)\). In homogeneous barycentric coordinates of sum one use the second, third and fourth entries
\[
 \left(\frac{1-\sum u_i}{1-a},u_2,u_3\right).
\]
Write \(P,Q,B,C\) for the successive coordinate unit vectors. The six vertices, with possible repetitions, become
\[
       P,Q,B,C,\quad U=(-ax,x,b,0),\quad W=(-ay,y,0,c).
\]

If \(p_1=p_2\) there is a base triangle of coordinates \(u_j\) as above with sum one. The height \((p_1+q_1)X_2\) ranges from zero to the affine function with vertex heights \(1,x,y\), where \(x=(p_1+q_1)/(p_1+q_2)\), \(y=(p_1+q_1)/(p_1+q_3)\) or \(y=0\) for \(Z\). Taking this height as second coordinate gives precisely the same compact vertex chart with \(a=1\). This includes parallel generating lines, or a projective apex at infinity, with no inference of strictness by approximation.

Consequently the parameter domain is
\[
   0<a\le1,\quad 0<x\le1,\quad 0\le t\le1,\qquad
   y=xt,\quad b=1-(1-a)x,\quad c=1-(1-a)y.
\]
On the limiting faces \(a=0\) and \(x=0\) the two extra points \(U,W\) lie in \([P,Q,B,C]\), so the body is a tetrahedron. The proof below covers boxes up to both faces after cancellation of factors positive at all physical parameters.

\subsection{A determinant test}

Give the reference tetrahedron \(\Delta\) volume one. Write \(S\) for a uniform barycentric vector on \(\Delta\), \(S_1,S_2,S_3\) for independent copies, and
\[
 g(z)=\frac{\mathbb E|\det(z,S_1,S_2,S_3)|}{D},\qquad
 J(A)=\mathbb E g(AS).
\]
In particular \(J(I)=1\). A column-sum-one matrix \(A\) of positive determinant gives an affine embedding on the sum-one hyperplane with volume factor \(\det A\). There is no positivity restriction on its entries.

On compactly supported probability laws in this hyperplane, the fourth root of the expected absolute determinant of four independent rows is concave under mixing. Indeed its fourth power is \(4!\) times the volume of the lift zonoid \(\mathbb E[0,S]\), as follows by the segment-sum determinant formula for finite supports and approximation. Mixtures give Minkowski combinations. Differentiate at the uniform tetrahedron along the segment to the law of \(A U_K\), with \(U_K\) uniform on any body of relative volume \(q\). The tangent inequality is
\[
       \left(\frac{q\det A\,C_K(4)}{D}\right)^{1/4}
                       \le \mathbb E g(AU_K).
\]
If \(K\) is the tetrahedron with disjoint interiors of tetrahedra \(D_i\Delta\) removed, write \(p_i=|\det D_i|\) so \(q=1-\sum_i p_i\). It suffices to have
\[
          J(A)-\sum_i p_i J(AD_i)<q^{5/4}(\det A)^{1/4}.
\]
For any \(\lambda>0\) the right side is at least \(5\lambda q/4-\lambda^5/(4\det A)\), by maximization in \(\lambda\). Thus an upper bound \(J(A)\le H\) and lower bounds \(J(AD_i)\ge L_i\) certify the strict comparison whenever
\begin{equation}
   F=\frac54\lambda-\frac{\lambda^5}{4\det A}-H
        +\sum_i p_i\left(L_i-\frac54\lambda\right)>0. \label{eq:affinecert}
\end{equation}
Each \(L_i\) is a single affine function of the moving vertices. They can be valid simultaneously over the full parameter space. The matrices \(A\) enter only through their listed rational entries.

\subsection{Two enclosing tetrahedra}

\emph{Vertex cut.} For \(a<1\) return to the original \(u\)-coordinates and write the enclosing tetrahedron as \([O,E_1,E_2,E_3]\), where \(O\) is the origin and the \(E_i\) are the unit vectors. The plane through \(aE_1,bE_2,cE_3\) cuts off the corner at \(O\) (Figure~\ref{fig:cuts}). In barycentric coordinates of this enclosure the omitted tetrahedron has columns
\[
  (1,0,0,0),\quad (1-a,a,0,0),\quad(1-b,0,b,0),\quad(1-c,0,0,c).
\]
Its relative volume is \(p=abc\). The lower affine form uses the coordinates \((1,a,b,c,0)\).

\emph{Edge cut.} For \(x<1\), put \(r=ax/b,\ s=ay/c\). In the compact vertex chart use \([P,Q,B,C]\) as the reference tetrahedron. Apply to the prism the invertible affine map fixing \(P,Q\) and taking
\[
 B\mapsto B_P=B+r(P-B),\quad C\mapsto C_P=C+s(P-C).
\]
Then \(U,W\) become \(B_Q=B+x(Q-B)\), \(C_Q=C+y(Q-C)\). The retained vertices are \(P,Q,B_P,B_Q,C_P,C_Q\). For \(a<1\) they correspond, in order, to \(E_1,aE_1,E_2,bE_2,E_3,cE_3\) in the vertex cut. The plane through the four intersection points cuts off the edge \(BC\). In the new coordinates \(\nu\) the retained half-space is
\[
       \nu_P/a+\nu_Q\ge \frac{x}{1-x}\nu_B+\frac y{1-y}\nu_C.
\]
The omitted part triangulates by coning from \(C\) and splitting its opposite quadrilateral along \(B_Q C_P\). The columns and volumes are
\[
\begin{array}{c|c}
 B,C,B_P,B_Q & rx\\
 C,B_P,B_Q,C_P & (1-r)xs\\
 C,C_P,B_Q,C_Q & (1-x)ys
\end{array}
\]
including zero volumes when \(y=0\). The three lower bounds use coordinates \((1,x,y,r,s)\).

At \(a=1\) the vertex cut degenerates, as does the edge cut at \(x=1\). In either case the first omitted tetrahedron has mass one and the others have mass zero. The left side of \eqref{eq:affinecert} is then \(L_1-H-\lambda^5/(4\det A)<0\). Thus every positive determinant test uses a valid enclosure. On the common boundary \(a=x=1\) both tests fail. The covariance test below is essential here.

\begin{figure}[tb]
\centering
\begin{tikzpicture}[scale=1.06,font=\small,
   frame/.style={black!70,line width=.55pt},
   face/.style={blue!65!black,thick},tag/.style={font=\footnotesize,inner sep=1pt}]
\pgfmathsetmacro{\va}{.5}
\pgfmathsetmacro{\vb}{.65}
\pgfmathsetmacro{\vc}{.8}
\pgfmathsetmacro{\ex}{(1-\vb)/(1-\va)}
\pgfmathsetmacro{\ey}{(1-\vc)/(1-\va)}
\pgfmathsetmacro{\er}{\va*\ex/\vb}
\pgfmathsetmacro{\es}{\va*\ey/\vc}
\begin{scope}
 \coordinate (O) at (0,0);   \coordinate (A1) at (3.7,0);
 \coordinate (A2) at (0,2.8); \coordinate (A3) at (3.5,2.2);
 \coordinate (F1) at ($(O)!\va!(A1)$);
 \coordinate (F2) at ($(O)!\vb!(A2)$);
 \coordinate (F3) at ($(O)!\vc!(A3)$);
 \fill[blue!12] (F1)--(F2)--(F3)--cycle;
 \draw[frame,densely dashed] (O)--(A3);
 \draw[frame] (O)--(A1)--(A3)--(A2)--cycle (A1)--(A2);
 \draw[face] (F1)--(F2)--(F3)--cycle;
 \foreach \v in {F1,F2,F3}{\fill[blue!65!black] (\v) circle(1.3pt);}
 \node[below left] at (O) {\(O\)}; \node[below right] at (A1) {\(E_1\)};
 \node[above left] at (A2) {\(E_2\)}; \node[above right] at (A3) {\(E_3\)};
 \node[tag,below] at (F1) {\(aE_1\)}; \node[tag,left] at (F2) {\(bE_2\)};
 \node[tag,right] at (F3) {\(cE_3\)};
 \node at (1.85,-.65) {Cut at \(O\)};
\end{scope}
\begin{scope}[xshift=5.95cm]
 \coordinate (P) at (0,0);   \coordinate (Q) at (3.7,0);
 \coordinate (B) at (0,2.8); \coordinate (C) at (3.5,2.2);
 \coordinate (BP) at ($(B)!\er!(P)$); \coordinate (BQ) at ($(B)!\ex!(Q)$);
 \coordinate (CP) at ($(C)!\es!(P)$); \coordinate (CQ) at ($(C)!\ey!(Q)$);
 \fill[blue!12] (BP)--(BQ)--(CQ)--(CP)--cycle;
 \draw[frame,densely dashed] (P)--(C);
 \draw[frame] (P)--(Q)--(C)--(B)--cycle (Q)--(B);
 \draw[face] (BP)--(BQ)--(CQ)--(CP)--cycle;
 \foreach \v in {BP,BQ,CP,CQ}{\fill[blue!65!black] (\v) circle(1.3pt);}
 \node[below left] at (P) {\(P\)}; \node[below right] at (Q) {\(Q\)};
 \node[above left] at (B) {\(B\)}; \node[above right] at (C) {\(C\)};
 \node[tag,left] at (BP) {\(B_P\)}; \node[tag,below left] at (BQ) {\(B_Q\)};
 \node[tag,above left] at (CP) {\(C_P\)}; \node[tag,right] at (CQ) {\(C_Q\)};
 \node at (1.85,-.65) {Cut along \(BC\)};
\end{scope}
\end{tikzpicture}
\caption{One prism in its two tetrahedral enclosures, with \((a,b,c)=(1/2,13/20,4/5)\). The shaded sections are shown through the enclosures. The prism lies opposite \(O\) across the triangle and opposite \(BC\) across the quadrilateral.}
\label{fig:cuts}
\end{figure}

\emph{Covariance test.} In the compact vertex chart triangulate from \(Q\), with cells
\[
   [P,Q,B,C],\quad [Q,B,C,U],\quad [Q,U,C,W]
\]
of relative volumes \(1,ax,aby\). The opposite quadrilateral \(BUWC\) uses diagonal \(CU\). For column matrices \(M_j\) of these cells with weights \(w_j\), set
\[
    m=\sum w_j,\qquad G=\sum_j w_j M_j (I+\mathbf1\mathbf1^\top) M_j^\top.
\]
Then \(G=20m\mathbb E[U_K U_K^\top]\) by the barycentric second moment. Replace the first coordinate of \(U_K\) by the sum, which is one, and take a Schur complement. It follows that \(\det G=(20m)^4\det\operatorname{Cov}(U_{K,2:4})\). The ordinary coordinate volume is \(m/6\), so \(V^2=160000m^6/(36\det G)\). The first part of Theorem~\ref{thm:other} applies whenever
\begin{equation}
                     16\cdot160000m^6-36\cdot133^2\det G>0. \label{eq:covcert}
\end{equation}
For example, \(a=x=t=1\) gives the product of a triangle and an interval. Here \(V=36>133/4\) while neither determinant test applies. The strict covariance inequality persists on a neighborhood of this point. The finite cover in the next section checks the full common boundary and its neighboring boxes.

\section{Evaluating the affine bounds}\label{sec:angular}
We derive the cofactor integral \eqref{sp:cofactor-charts} and its
analogue for \(J(M)=\mathbb E g(MS)\), where \(S\) is uniform on the
reference tetrahedron and \(M\) is a \(4\times4\) matrix. For a fixed
normal \(h\), averaging \(|h\cdot MS|\) over \(S\) gives
\(B(M^\top h)\), where \(B(z)=\mathbb E|z\cdot S|\) is even,
convex and positively homogeneous.

Generate each of the three random rows defining \(g\) by normalizing four independent rate-one exponentials. Their sums are independent of their directions and have mean four. The unnormalized mean absolute determinant with fixed fourth row \(z\) is \(64Dg(z)\).

The row space of the three exponential vectors has a mixed-sign projective normal almost surely. Normalize one entry to one and write \(w=(1,w')\). The three rows can be written as \((-w'\cdot y_i,y_i)\). The Jacobian in the first entries is \(|\det(y_i)_i|\). A second such factor and \(|w\cdot z|\) come from the determinant. For the cone and height
\[
 C=\{y\ge0:w'\cdot y\le0\},\qquad l(y)=\mathbf1\cdot y-w'\cdot y,
\]
integrating the squared determinant by double expansion gives the density for \(64Dg(z)\)
\begin{equation}
                 6|w\cdot z|\det\left(\int_C yy^\top e^{-l(y)}dy\right)dw'. \label{eq:density}
\end{equation}
Zero entries, nonunique orderings and degenerate charts have measure zero by nonzero polynomial identities. For \(64DJ(M)\) use \(B(M^\top w)\) in place of the absolute value.

When the chosen entry has the unique sign, \(w=(1,-a,-b,-c)\) with \(a,b,c>0\). The octant moment determinant in \eqref{eq:density} is \(4[(1+a)(1+b)(1+c)]^{-5}\), by diagonal scaling of \(I+\mathbf1\mathbf1^\top\). Substitute \(u=1/(1+a),v=1/(1+b),s=1/(1+c)\) and absorb \(uvs\) into the normal. With an immaterial global sign, the new normal and density after the common factor \(24\) are
\[
 h=(-uvs,(1-u)vs,u(1-v)s,uv(1-s)),\qquad W=u^2v^2s^2.
\]
Use the four cyclic coordinate shifts, one for each possible isolated sign.

For equal sign counts, give the entry of maximum absolute value the value one and write \(w=(1,a,-b,-c)\) with \(b\ge c>0,\ a>0\). The quadrilateral \(l=1\) has cyclic vertices
\[
   (0,1,0)/(1+b),\ (0,0,1)/(1+c),\
   (c,0,a)/(a+c),\ (b,a,0)/(a+b).
\]
The absolute three-column determinants of the triangles on one diagonal are
\[
 p=\frac b{(1+b)(1+c)(a+b)},\qquad
 q=\frac{ac}{(1+c)(a+b)(a+c)}.
\]
The other diagonal gives \(p',q'\) by interchanging \(b,c\). Put \(L=p+q=p'+q'\).

Choose linear coordinates with third coordinate \(l\) and the two diagonals along the section axes, each of length one. Translation on this section is available by adding multiples of \(l\). After a choice of signs the section vertices are
\((R,0),(0,H),(R-1,0),(0,H-1)\), with \(R=p/L,\ H=p'/L\). The coordinate map has absolute determinant \(1/L\), by summing the two triangle determinants. For a uniform section point \(Y\), split into four triangles at the origin. Its coordinates are \(A V,B' T\) where \((V,T,1-V-T)\) is uniform barycentric, \(A=R,R-1\) with probabilities \(R,1-R\), \(B'=H,H-1\) with probabilities \(H,1-H\), all three draws independent. Writing \(r=R(1-R),h_*=H(1-H)\), the two variances are \((1-r)/18,(1-h_*)/18\) and covariance \(-(2R-1)(2H-1)/36\). Thus \(\det\operatorname{Cov}Y=(1-4rh_*)/432\).

In the normalized cone, total exponential mass equals one by the section area \(1/2\). The height has law Gamma(3,1) independently of \(Y\). The moment matrix is \(12\mathbb E[(Y,1)(Y,1)^\top]\). Returning to original coordinates multiplies its determinant by \(L^5\), so the coefficient in \eqref{eq:density} is \(24L(L^4-4pqp'q')\).

Order the three smaller magnitudes as \(u,uv,uvs\). The choice of rank of the positive \(a\) yields three charts with
\[
 \begin{array}{c|c}
    (a,b,c) & h\\\hline
    (u,uv,uvs)&(1,u,-uv,-uvs)\\
    (uv,u,uvs)&(1,uv,-u,-uvs)\\
    (uvs,u,uv)&(1,uvs,-u,-uv)
 \end{array}
\]

All 24 coordinate permutations are used in each chart. The Jacobian gives
\[
              W=u^2vL(L^4-4pqp'q').
\]
In all charts \(h\) is separately affine and
\begin{equation}
     J(M)=\frac{3}{8D}\sum_{\text{charts and orders}}\int_{[0,1]^3}
                                      W B(M^\top h)\,du\,dv\,ds.       \label{eq:angular}
\end{equation}

\subsection{Upper and lower sums}

Subdivide each axis into \(m\) equal intervals, \(2m\) in the isolated-sign chart. On one box let \(h_j\) be its eight corner normals and \(b_j\) its trilinear corner basis functions. They are the products of normalized local coordinates or their complements. Write
\[
                 \gamma_j=\frac{3}{8D}\int_{\rm box}W b_j.
\]
All are positive. Since \(h=\sum_j b_jh_j\) pointwise, the contribution to \eqref{eq:angular} lies between
\[
     B\left(M^\top\sum_j\gamma_j h_j\right)
        \quad\hbox{and}\quad
     \sum_j B(M^\top \gamma_j h_j).
\]
These are Jensen's inequality and convex interpolation. The lower list therefore has one weighted vector per box. The upper list combines repeated corner weights for shared grid points, using positive homogeneity. The statement is true for an arbitrary real matrix \(M\). The normal interpolation itself has no truncation error.

\subsection{Error bounds and the finite cover}
We describe the verification in enough detail to distinguish the finite inequalities in the data from the continuous inequalities they imply. The two meshes use \(m=8,12\). Each witness specifies an enclosing tetrahedron, a rational matrix \(A\), a positive dyadic \(\lambda\), a bound \(H\) for \(J(A)\) and an affine minorant \(L_i\) for each omitted tetrahedron. The trial coordinates used to choose a supporting plane need not approximate the optimum.

In the isolated-sign chart the integrals of \(W b_j\) are products of elementary cubic integrals. In a mixed chart expand \(u^2vL^5\) and \(4u^2vLpqp'q'\) separately into positive terms. In one coordinate each term times a corner basis function has a numerator \(x^j(1\pm \xi)/2\) up to a positive factor, \(0\le j\le6\), and at most fifteen reciprocal affine factors. Here \(x=A_0+B_0\xi\), \(|\xi|\le1\), on one mesh interval. Indeed each of the four triangle determinants after cancellation has numerator from \(1,v,s,vs\) and a denominator that is a product of three terms one plus a square-free monomial. After dividing by their values at the center, these factors have denominators \(1+\beta\xi\) with \(0\le\beta\le\kappa=1/17\). Hence the degree-sixteen truncation has relative error at most \(\eta\) in \eqref{sp:reciprocal-tail}.

The truncated integrand has degree at most 23. After normalizing \(x\) by its maximum, the numerator polynomial has absolute coefficient sum at most one. Its mean is at least \(\int_0^1 z^6(1-z)\,dz=1/56\), since \(x/\max x\ge(1+\xi)/2\). Its coefficient sum after multiplication by the truncated reciprocal, divided by the true mean of the integrand, is therefore at most \(100((1+\kappa)/(1-\kappa))^{15}\). The twelve positive rational nodes and weights used here reproduce the centered moments through degree 23 to error \(\delta<10^{-18}\). Their moment errors times this coefficient bound control the polynomial part. The relative tail error at both the integral and the nodes then gives \eqref{eq:angular-axis-error}. Since \(pq,p'q'\le L^2/4\), the relative error after all three integrations and the subtraction is again at most \(\tfrac53((1+e_1)^3-1)<10^{-10}\).

For clarity we give the rounding tolerances used with this estimate. In units of \(2^{-160}\), downward rounding of the chart coordinates and their products of lengths two and three costs at most \(1,3,5\) units, respectively. Each reciprocal denominator is \(1/(1+x)\) with \(x\ge0\) and costs at most six units including rounding. Products giving a triangle determinant then cost at most 24 units, and \(L\) costs at most 48. Since \(L\le2\), squaring twice costs at most 1545 units. The product \(4pqp'q'\) costs at most 396 units. Multiplication by \(L\) and the Jacobian gives absolute density error below \(10^4\,2^{-160}\). Positive weights have sum at most \(1+10^{-18}\) on each axis. Before conversion to mesh scale \(10^{32}\), the absolute error per integrated basis weight is below \(2\cdot10^4/(2^{160}m^3)\). The scaled weights exceed \(10^{14}\), as checked individually, so flooring costs less than \(10^{-14}\) in relative error. For \(3/(8D)\) one may use 32 terms of the alternating series in \(\pi=16\arctan(1/5)-4\arctan(1/239)\). The combined relative weight error is below \(10^{-9}\).

Put \(G(z)=\E[S\,\operatorname{sgn}(z\cdot S)]\), taking the sign at zero to be one. Then \(G(z)\cdot v\le B(v)\) with equality for \(v=z\). To evaluate \(G\), clip the barycentric tetrahedron at \(z\cdot S=0\). With one positive entry the positive region is the tetrahedron at that vertex; the one-negative case follows by reflection. If the entries satisfy \(a\le b<0<c\le d\), the four cut fractions measured from the positive vertices towards the negative ones are
\[
 p=c/(c-a),\quad q=c/(c-b),\quad r=d/(d-a),\quad s=d/(d-b).
\]
Cone from the vertex of value \(d\) and split the opposite quadrilateral. The three tetrahedra have masses \(pq,(1-p)qr,(1-q)rs\). Twice the mass times centroid of each, summed and decreased by the full centroid, gives \(G\). The formulas extend to zero coordinates by deleting zero-volume pieces or by using the one-sign case. With fractions rounded down in units of \(1/Q_{\rm cut}\), where \(Q_{\rm cut}=10^{22}\), the error in each cell mass and each component of a vertex sum is at most four units. Each vertex sum is at most four componentwise. The total error of each component of \(4G\) is at most \(200/Q_{\rm cut}\).

For an upper mesh node evaluate \(B(A^\top h)\) by its support at the same argument. For a lower node take the support at the recorded trial value after the omitted-cell map. This gives an affine function of \((1,a,b,c,0)\) or \((1,x,y,r,s)\). All parameters are nonnegative. Comparing the coefficients term by term and reserving the constant term for the error proves the recorded bound on the entire chart. Every matrix column has one-norm at most five, also after composition with the omitted-cell maps. The sum of the weighted infinity norms of the corner normals is at most 20 on the grids, as checked before the corners are combined. Thus the error per integral is at most \(100\cdot10^{-9}+100\cdot200/Q_{\rm cut}<10^{-6}\). Identity maps use \(J(I)=1\) exactly.

It remains to prove that the tests cover the parameter domain. Substitute \(y=xt\) in \eqref{eq:affinecert} and multiply by the positive common denominators, including \(b^2c^2\) in the edge chart. If the term independent of the omitted masses vanishes, cancel \(abc\) in the vertex chart or \(ax^2\) in the edge chart. These factors are positive for the physical parameters. Include the polynomial in \eqref{eq:covcert} as another test. In each axis convert powers into Bernstein coefficients by
\[
 z^j=\sum_{i=j}^n\frac{\binom ij}{\binom nj}\binom ni z^i(1-z)^{n-i}.
\]
If a polynomial has all coefficients strictly positive it is positive on the whole closed box, since the Bernstein basis is nonnegative and sums to one. Otherwise bisect in cyclic coordinate order and transform the coefficient tensors by exact midpoint subdivision. Neither \(t\) nor a boundary distance \(1-a\) or \(1-x\) is cancelled. On a collapsed enclosing chart the original test cannot be positive, as observed in Section~\ref{sec:facets}.

The \href{https://github.com/michaeliu4/sylvester-verification/tree/9ee10ff347e7ee2ab05967e05d2e3520c7c917ca/five-facets}{five-facet verification files} give the rational witnesses, verifiers and expected output. The two meshes verify 21 and 18 records, with 161 and 142 nonzero lower coefficients. The pre-error slacks are at least \(10000\cdot10^{-9}\) and \(10004\cdot10^{-9}\), respectively. All 813 terminal boxes passed, including 76 by covariance; the greatest subdivision depth was 19. Thus every nontetrahedral polytope with five facets passes a strict test, proving Theorem~\ref{thm:finite} together with Section~\ref{sec:slide} and \eqref{eq:five}.

\section{A comparison at every mass for bodies of constant width}\label{sec:width}

Write \(T_A(s)=|B_A(s)|/|A|\) for the relative volume of the trimmed
body at retained mass fraction \(s\). We prove Theorem~\ref{thm:width}
by bounding \(T_K(s)\) above and \(T_T(s)\) below on the same mass
intervals. The upper bound uses directions on the sphere. The lower
bound uses actual feasible cap centroids in the tetrahedron.

\subsection{A radial comparison at prescribed volume}
Normalize the width of \(K\) to two and put the centre of a smallest
enclosing ball at zero. Let \(R\) be its radius, \(B\) the unit ball,
\(v=|K|/|B|\), and \(\rho(u)=\max\{t:tu\in K\}\) for a unit vector \(u\).
For the support function \(h\) of \(K\), \(h(u)+h(-u)=2\) and \(h\le R\).
Thus \((2-R)B\subset K\subset RB\). The diameter is two, so Jung's
theorem gives \(R\le\sqrt{3/2}<49/40\). Thus \(a=31/40\) is a
uniform lower bound for \(\rho\). Isodiametry gives \(v\le1\).

The minimum of \(v\) itself is the subject of the three-dimensional Blaschke--Lebesgue problem \cite{LiuWidth}. For the random hull comparison the elementary estimate \(v\ge13/20\) suffices.
The difference body \(K-K=2B\) gives
\[
 S(K)=|K|+8\pi/3,
\]
where \(S(K)\) is surface area. Indeed, expanding \(|K-K|\) by mixed
volumes gives \(2|K|+6V(K,K,-K)\), while
\(2S(K)/3=V(K,K,2B)=|K|+V(K,K,-K)\).
Every plane projection has constant width two and hence area at least
\(2(\pi-\sqrt3)\) by the planar Blaschke--Lebesgue theorem.
Cauchy's projection formula gives
\(v\ge4-6\sqrt3/\pi>13/20\).

On a circumradius interval \(R_-\le R\le R_+\), use the phase
\begin{equation}
 \Phi(r)=\arccos\frac{4-R_+^2-r^2}{2R_+r},\qquad
 \Phi^{-1}(\arccos z)=\sqrt{4-R_+^2+R_+^2z^2}-R_+z .
 \label{wd:phase}
\end{equation}
It increases on \([2-R_+,R_+]\). At \(x=\rho(u)u\) with outer unit normal
\(n\), the opposite support point is \(x-2n\): every point on that
support plane is at distance at least two from \(x\), and the
diameter is two. Hence
\[
 n\cdot u\ge(4+\rho^2-R_+^2)/(4\rho).
\]
At almost every direction
\(|\nabla_{S^2}\log\rho|=\sqrt{(n\cdot u)^{-2}-1}\), by
differentiation of the radial graph. Substitution into
\eqref{wd:phase} gives \(|\nabla_{S^2}\Phi(\rho)|\le1\). At its
lower endpoint first truncate \(\Phi\) from below at a positive
constant, then pass to the uniform limit. Let \(\theta\in[0,\pi]\)
be polar angle and \(p=(1-\cos\theta)/2\) its uniform area rank.
The decreasing rearrangement \(\alpha(\theta)\) of \(\Phi(\rho)\)
is also 1-Lipschitz. Indeed the angular \(t\)-neighborhood of a
superlevel lies in the superlevel with value decreased by \(t\).
Spherical isoperimetry says that this neighborhood has at least the
area obtained by enlarging the equal-area polar cap by \(t\).

Schramm's antipodal covering theorem \cite[Theorem~1]{Schramm}
gives \((K\cup(-K))\supset(\sqrt{5-R^2}-1)B\) for width two.
For a direct proof
let \(r=\rho(u),q=\rho(-u)\), with outer normals \(n,m\) at the
two endpoints. The points \(ru-2n,-qu-2m\) belong to \(K\).
Their mutual distance is at most two, whence
\(2(n-m)\cdot u\le r+q+2\). Bounding their distances from zero
by \(R\) gives \(4n\cdot u\ge(4+r^2-R^2)/r\) and
\(-4m\cdot u\ge(4+q^2-R^2)/q\). Together these imply
\((4-R^2)(1/r+1/q)\le r+q+4\). Consequently
\(\max(r,q)\ge\sqrt{5-R^2}-1\). Thus at least half
of the directions have \(\rho\ge\sqrt{5-R_+^2}-1\). Its phase is
\(M=\arccos(1/R_+)\), so
\[
 \alpha(\theta)\ge F(\theta)=
       \max(0,M-\max(0,\theta-\pi/2)).
\]

For \(R_->2/\sqrt3\) we improve the upper bound \(\rho\le R_+\).
The circumcontacts \(Ru_i\) have a minimal subset whose convex hull
contains zero: otherwise a small displacement of the centre shortens
the maximal radius, by separation and compactness. At most four are
needed. Two antipodal contacts would give \(R\le1\), and three
contacts in a plane through zero would give \(R\le2/\sqrt3\) by planar
Jung, since their circumcentre lies in their triangle. Thus there are
four, affinely independent with strictly positive weights \(\lambda_i\)
summing to one and \(\sum_i\lambda_i u_i=0\).
With \(m=2/R^2-1\), the diameter gives \(u_i\cdot u_j\ge-m\).
Taking the scalar product with \(u_i\) shows \(\lambda_i\le m/(1+m)\).
For \(w=\lambda_i+\lambda_j\ge(1-m)/(1+m)\), the same identity gives
\[
 \tfrac12 w^2(1+u_i\cdot u_j)\le|\lambda_i u_i+\lambda_j u_j|^2
     \le m w(1-w).
\]
The upper bound pairs this vector with the negative sum of the two
remaining vectors. Pairwise half-angles therefore have cosine at most
\(z_0=\min(1,\sqrt{2}m/\sqrt{1-m})\).
The convex hull of the \(u_i\) contains the ball of radius
\(\gamma=\sqrt{1-4/(3R^2)}\) about zero. Indeed its nearest facet
contains the perpendicular projection of zero, since the centred
inscribed ball touches the facet there. The distance from that
projection to its three vertices is the radius of their smallest
enclosing circle (its centre belongs to their triangle), at most
\(2/(\sqrt3 R)\). Pythagoras gives the assertion.

Put \(W(u)=\max_i(-u_i\cdot u)\). In the spherical Voronoi cell of
\(-u_i\), denote by \(\beta_i(\phi)\) the angle at its boundary on
the radial geodesic of azimuth \(\phi\) from the site. Then
\(\gamma\le\cos\beta_i\le z_0\). Uniform spherical area gives
\[
 {\Prb}(W\le z)=\frac1{4\pi}\sum_{i=1}^4
       \int_0^{2\pi}(z-\cos\beta_i(\phi))_+\,d\phi,\qquad 0\le z\le1 .
\]
This is convex in \(z\), vanishes at \(\gamma\), and equals \(2z-1\)
on \([z_0,1]\) by the four disjoint polar caps.
Gnomonic projection, with radius \(\tan\beta\), turns each of the
at most three sides of one cell into a line segment. The distance
from the site to this line is \(D=\tan(\angle(u_i,u_j)/2)
\le D_*=\sqrt{(1+m)/(1-m)}\). Measured from its perpendicular,
\(\cos\phi=Dk/\sqrt{1-k^2}\), \(k=\cos\beta\).
Each side has at most two monotone branches in \(\phi\). Their absolute
Jacobian \(D/[(1-k^2)\sqrt{1-(1+D^2)k^2}]\) increases in \(D\).
Summing the 24 possible branches gives, for \(\gamma\le z<
(1+D_*^2)^{-1/2}\),
\begin{equation}
 {\Prb}(W\le z)\le\frac6\pi\int_\gamma^z
       \frac{(z-k)D_*\,dk}{(1-k^2)\sqrt{1-(1+D_*^2)k^2}}.       \label{wd:polygon}
\end{equation}
One may everywhere use \(\gamma,m,z_0,D_*\) computed at \(R_-\):
this decreases \(\gamma\), increases the upper bounds, and the
enlarged \(z_0\) still lies in the disjoint-cap range. Chords of any
upper bounds for this convex distribution function give further
upper bounds. Inverting their lower convex hull gives a lower
quantile \(w(p)\) for \(W\). Since \(K\subset Ru_i+2B\) for each
contact, its decreasing radial quantile is bounded above by
\[
 r_{\rm up}(\theta)=\min\bigl(R_+,
       \sqrt{4-R_-^2+R_-^2w(p)^2}-R_-w(p)\bigr).
\]
This follows by solving the four ball inequalities on each ray and
using monotonicity in both \(R\) and \(W\ge0\). In the initial
interval \(R\le1.180\) take \(r_{\rm up}=R_+\).

Let \(G(\theta)=\Phi(r_{\rm up}(\theta))\), using the feasible
interval for \(\Phi\). Choose \(c\) so the radial model
\[
 r_c(\theta)=\Phi^{-1}\!\left(\max(F(\theta),\min(G(\theta),c-\theta))\right)
\]
satisfies \(\E r_c^3=v\); expectation uses uniform \(p\).
The endpoint profiles bound the true rearrangement from below and
above, and the model changes continuously between them. Its cube
dominates the actual radial cube in convex order. Indeed
\(c-\theta-\alpha(\theta)\) is nonincreasing. Clipping between the
two bounds preserves the weak sign on either side of its crossing.
The equimean decreasing profiles therefore have a single crossing,
with the model larger first. Subtracting a supporting line to any
convex test at the common crossing value proves the convex-order
inequality, including equality plateaus.

\subsection{Three upper bounds for the trimmed volume}
Write \(X=r_c/v^{1/3}\), so \(\E X^3=1\) and \(X\ge a\).
For \(0\le b\le a\) put
\[
 D_b=\E\!\left[(X-1)^2
       \{3X^2+2X+1-2b^2(2X+1)\}\right].
\]
The integrand is the remainder after subtracting the tangent,
in \(X^3\) at one, of \(3X^4+6b^2X^2\); this is convex in \(X^3\)
on \(X\ge b\). Thus \(D_b\) also bounds the corresponding quantity
for the body's radius. It is affine in \(b^2\).

For a unit direction \(u\), the support of \(B_K(s)\) is bounded
above by \(h+(s|K|)^{-1}\int_K(u\cdot y-h)_+\,dy\) at any
threshold \(h\). Choose \(h=bv^{1/3}\) in every direction and average.
The average hinge integrated in a ball of radius \(r\), divided by
\(|B|\), is \((r-h)_+^3(3r+h)/16\), by direct integration over
parallel disks. Interchanging the radial integral for \(K\) with the
uniform direction average gives the expectation of this expression
at \(r=\rho\). Urysohn's inequality bounds the volume radius by
the mean support function. Expanding the polynomial therefore gives
\begin{equation}\label{wd:moment}
 T_K(s)\le
 \left[b+\frac{(1-b)^3(3+b)+D_b}{16s}\right]^3.
\end{equation}

For \(0<p\le1/2\), define \(b_p\in[0,1]\) by
\((1-b_p)^2(2+b_p)/4=p\) and
\(H(p)=3(1+b_p)^2/[4(2+b_p)]\). These are the threshold and
centroid height of a unit-ball cap of relative volume \(p\).
In opposite directions take caps of \(K\) of relative volume \(t\).
Half their difference lies in \((K-K)/2=B\), and its height in
the chosen direction is at least the average of the two signed
thresholds. Its volume is at least \(t|K|\) by Brunn--Minkowski.
Thus that average is at most \(b_{vt}\). Integrate in \(t\) from
zero to \(s\) and divide by \(s\). The averages of the projection
quantiles give the support heights of the trimmed bodies. The mean
of the opposite supports of \(B_K(s)\) is thus at most \(H(vs)\).
Brunn--Minkowski for \((B_K(s)-B_K(s))/2\) yields
\begin{equation}\label{wd:ball}
                 T_K(s)\le H(vs)^3/v,\qquad 0<s\le1/2 .
\end{equation}

At a support point \(x\) of normal \(u\), \(K\subset x-2u+2B\).
Any selector of mass \(s|K|\) in this ball has mean height at most
\(h_K(u)-t\), where \(t=2[1-H(vs/8)]\). Thus \(B_K(s)+tB\subset K\).
On the circumradius band ending at \(R_+\) we may use any inner
radius \(r_{\rm in}\) between \(a\) and \(2-R_+\).
Since \(r_{\rm in}B\subset K\), the inner parallel set
\(K\mathbin{\sim}yB=\{z:z+yB\subset K\}\) contains
\((1-y/r_{\rm in})K\) for \(0\le y\le r_{\rm in}\).
Its surface area is at least \((1-y/r_{\rm in})^2 S(K)\) by monotonicity.
Integration of the surface areas by the distance-to-boundary
coarea formula and \(S(K)/|K|=1+2/v\) give, when \(t<r_{\rm in}\),
\begin{equation}\label{wd:erosion}
 T_K(s)\le1-(1+2/v)t\bigl(1-t/r_{\rm in}+t^2/(3r_{\rm in}^2)\bigr).
\end{equation}

\subsection{Tetrahedral lower bounds}
Write \(\lambda_i\), \(0\le i\le3\), for barycentric coordinates
in \(T\). A cap \(\sum_i x_i\lambda_i\ge t\) of mass at least \(s\)
has its centroid in \(B_T(s)\): thin the cap indicator by a constant.
For increasing knots \(x_0,\ldots,x_n\), the probability that a
uniform barycentric vector on the \(n\)-simplex satisfies this
inequality is the divided difference
\([x_0,\ldots,x_n](\,\cdot-t)_+^n\). To see the normalization,
integrate the \(n\)-th derivative of the function over the standard
barycentric simplex in \(n\) free coordinates. The fundamental
theorem of calculus in the first and last barycentric coordinates
yields the divided-difference recursion, and the derivative is
\(n!\,\mathbf1_{(t,\infty)}\) almost everywhere. Limits give
repeated knots; the cap plane is null for a nonconstant vector.
Duplicating knot \(x_i\) splits the corresponding coordinate into
two nonnegative labels. Integrating over the splits weights the
original simplex by \(4\lambda_i\). Thus if \(m_i\) denotes the
fourth divided difference with this repeated knot, the original cap
centroid has coordinates \(m_i/\sum_jm_j\).

Use cumulative knots with successive gaps \(i^3,j^3,k^3\), where
\(i+j+k=M\), and first knot zero. For each requested mass, bisect
on the integer threshold grid of step \(2^{-19}\) to find a feasible
cap. In the chamber \(\lambda_0\le\lambda_1\le\lambda_2\le\lambda_3\)
use coordinates \(y=(3(\lambda_1-\lambda_0),2(\lambda_2-\lambda_1),
\lambda_3-\lambda_2)\). The chamber maps onto the nonnegative
coordinate simplex \(\sum y_i\le1\), with the centroid at zero.
The computed centroids belong to this chamber, and a zero knot gap
gives a zero corresponding \(y\)-coordinate by symmetry.
Triangulate the integer triangle \(i+j+k=M\) by its unit lattice
triangles in the \((i,j)\) plane. Each triangle of computed vectors
\(y_1,y_2,y_3\), coned to zero, lies inside the trimmed body by
convexity. The certificate checks every oriented determinant
\(\det(y_1,y_2,y_3)\ge0\), as well as the face conditions and
\(\sum y_i>0\). The cones have disjoint interiors up to null sets.
Indeed linearly interpolate the computed vectors on the parameter
triangle and radially project onto \(\sum y_i=1\). This continuous
map preserves each face of the parameter simplex, hence is
homotopic to the identity through face-preserving maps. Its degree
at every interior regular value is one. Off the finitely many
images of edges and degenerate triangles, each preimage thus counts
positively and there is exactly one. The determinant is the
fraction of a chamber occupied by its cone. Permutation symmetry
makes their sum a lower bound for \(T_T(s)\).
Concavity of \(s\,T_T(s)^{1/3}\) follows from Brunn--Minkowski
on sections of the convex set of pairs
\((\E f,\E[Xf])\). Hence chords of downward-rounded raw cube
roots give lower bounds between computed masses.

\subsection{The comparison on all mass intervals}
For \(0<s\le10^{-3}\) no finite grid is needed. Set
\(t_i=\min(4\lambda_i,1)\) and, off the centroid,
\(q_i=(4\lambda_i-t_i)/\sum_j(1-t_j)\).
The column-stochastic matrix with entries
\(t_j\mathbf1_{\{i=j\}}+q_i(1-t_j)\) maps \(T\) into itself,
sends its centroid to \(\lambda\), and has determinant \(\prod_i t_i\).
The last identity follows by the rank-one determinant formula and
\(q_i(1-t_i)=0\), with boundary cases by continuity.
Thus \(\lambda\in B_T(s)\) whenever \(\prod_i t_i\ge s\).
If exactly \(k\) coordinates \(y_i=4\lambda_i\) lie below one,
their restricted density is
\((3/32)(k-\sum_i y_i)^{3-k}/(3-k)!\), \(1\le k\le3\),
by integrating the other coordinates above one. Writing \(L=-\log s\),
integration over \(\prod y_i\le s\), and summation over the choices
of the \(k\) labels, give, in units of \(3/32\), respectively
\(2(s-s^2+s^3/3),6(2sL+s^2),4s(1+L+L^2/2)\). In particular
\[
 1-T_T(s)\le \tfrac{3s}{32}(6+16L+2L^2+4s+2s^2/3)
                 <0.65\sqrt{s}.
\]
After division by \(\sqrt{s}\) each log term decreases with \(L\)
for \(L>\log 1000>4\), and \(\log 1000<7\) suffices at the endpoint.
For cap height \(h=1-b_p\), one has
\((1-H(p))/\sqrt p=(8-3h)/[2(3-h)^{3/2}]\), increasing in \(h\).
Consequently \(t\ge t_0=\sqrt{8vs/27}\). Integrating the surface
loss only to \(t_0<a\) as in \eqref{wd:erosion}, and using
\(\sqrt v+2/\sqrt v\ge3\), gives
\(1-T_K(s)\ge3\sqrt{8s/27}(1-\sqrt{8/(27000)}/a)>1.5\sqrt{s}\).

For the remaining intervals we describe the finite certificate.
Its integer bounds are given here so that the numerical precision
needed in this comparison is visible.
In \eqref{wd:polygon} use 16 internal \(z\)-nodes equally spaced
between \(\gamma\) and \((1+D_*^2)^{-1/2}\), excluding the endpoints.
At each node use 16 equal integration intervals and the right
endpoint for the increasing Jacobian, integrating \(z-k\) exactly.
Round the input lower endpoint down, \(D_*\) up, the internal
upper endpoint down, every square root in a denominator down, and
\(6/\pi\) up to \(636/333\). Round each probability ceiling up to a
multiple of \(10^{-7}\). Add \((\gamma,0),(z_0,2z_0-1),(1,1)\)
with \(z_0\) rounded up and clipped at one. Invert the lower convex
hull to obtain the radial upper profile.

Use the initial band \(R\le1.180\) and consecutive bands of width
\(0.001\) from \(1.180\) to \(1.225\). Partition \(p\) into 700 equal
intervals and \(\cos c\) into 840 equal intervals in \([-1,1]\);
one final interval ranges from \(c=\pi\) to saturation of the
upper profile. The model increases with \(c\) and decreases with
\(p\), so opposite corner values enclose every radius in a cell.
Average the lower and upper cubes to enclose \(v\), then divide each
radius interval by the corresponding cube-root bounds for \(v\).
For \(b=0,a\), the derivative of the tangent remainder at \(X\) is
\(12X(X-1)(X-b^2)\). Since \(X\ge a>b^2\), the remainder attains
its maximum on a normalized radius interval at an endpoint. Average these maxima
over the 700 ranks.

Collect the upper bounds in five circumradius groups, ending at
\(1.180\), \(1.191\), \(1.202\), \(1.213\), and \(1.225\), and the 70 volume
bins of width \(0.005\) beginning at \(0.65\), retaining every group
whose enclosing intervals meet. With outward arithmetic at unit
\(2^{-20}\), 294 of the 350 pairs remain, and their largest two
moment bounds are \(149836/2^{20}\) and \(61408/2^{20}\).
In particular \(D_0\le7/40\) and \(D_a\le77/1000\).
Interpolate these two bounds linearly in \(b^2/a^2\) in
\eqref{wd:moment}; on the central band use the bounds for the
individual group. To use the other comparators on a volume bin
\([l,h]\), bound \eqref{wd:ball} at \(l\). The preceding cap-height
formula shows that \(t(v)/\sqrt v\) increases, while
\(\sqrt v+2/\sqrt v\) decreases for \(v\le1\).
Thus \((1+2/v)t(v)\ge(1+2/h)\sqrt{h/l}\,t(l)\).
Use \(t(h)\) in the decreasing multiplier of \eqref{wd:erosion};
the computation checks \(t(h)<r_{\rm in}\) with \(r_{\rm in}=2-R_+\).
In the outer two mass
bands the five volume intervals with endpoints \(0.65\), \(0.80\),
\(0.84\), \(0.88\), \(0.92\), and \(1\) suffice, with the uniform
choice \(r_{\rm in}=a\).

For the tetrahedron use \(M=26\) at 25 masses in \([.001,.5]\)
and \(M=52\) at 15 masses in \([.055,.092]\), with one common
mass. Sum determinants rounded down to \(10^{-9}\) and \(10^{-11}\),
respectively, and round the resulting cube roots down to \(10^{-10}\)
before taking chords. On each mass interval bound the tetrahedron
at the right endpoint, as \(B_T(s)\) decreases under inclusion.
Bound \(K\) at the left endpoint by the same monotonicity, taking
the smallest of the three available upper bounds in each parameter
group and then the largest over groups. Intervals begin at width
\(0.001\) and are bisected until strict. The certified floors of the
minimum gap on each band, in units of \(10^{-10}\), are
\[
\begin{array}{c|r|r}
 \text{mass band} &\text{intervals}&
     \lfloor 10^{10}\,\text{lower gap}\rfloor\\ \hline
 {[.001,.055]}&54&77003258\\
 {[.055,.120]}&69&6490240\\
 {[.120,.500]}&380&52766635 .
\end{array}
\]
The closest interval is \([.0665,.067]\). The accompanying
\href{https://github.com/michaeliu4/sylvester-verification/tree/9ee10ff347e7ee2ab05967e05d2e3520c7c917ca/constant-width}{constant-width verifier} reconstructs both
spatial bounds from the defining inequalities and checks all 503
mass intervals.

\begin{proof}[Completion of the proof of Theorem~\ref{thm:width}]
Complementary selectors give \(sB_A(s)=g_A-(1-s)B_A(1-s)\), with
\(g_A\) the centroid. Therefore the sign of \(T_T(s)-T_K(s)\)
is preserved by reflection, proving the result for all \(0<s<1\).
The volume identity for this last step is the three-dimensional case of the integral formula in \cite[Proposition~4.2]{Aiger}; see also \cite[Section~2]{Require} and \cite[Proposition~3.2]{PT}. In our notation it reads
\[
 C_A(N)=4\binom N4\int_0^1 s^3(1-s)^{N-4}T_A(s)\,ds .
\]
One derivation uses the lifted zonotope \(M^{-1}\sum_{i=1}^M
[0,(1,X_i)]\). Its lower tiling after adding the lifting coordinate
\(|X_i|^2\) has one parallelotope per four points. Its volume is
\(\delta/M^4\), where \(\delta=|\det(1,X_i)_{i=1}^4|\), and its
first coordinate ranges from \(J/M\) to \((J+4)/M\), with \(J\)
the number of other points in their open circumball. This follows
by minimizing the last coordinate minus the affine interpolant of
the four heights: generators with negative cost are fully included
and the four zero-cost generators vary freely. Lower facets project
with disjoint interiors. Given the four points, \(J/M\) converges
in probability to the ball mass \(q\). The zonotopes converge in
Hausdorff distance to the lift zonoid by the uniform law of large
numbers for their bounded Lipschitz support functions. Its section
at \(s\) is \(sB_A(s)\) by the support characterization
\(h(a,u)=\E(a+u\cdot X)_+\). The weighted section integral is the four-dimensional volume integral of \(w\) of the first coordinate. In the empirical zonotope its tile contributes \(\delta M^{-4}(w(J/M)+O(\omega_w(4/M)))\), where \(\omega_w\) is the modulus of continuity. There are \(\binom M4\) tiles. Off the limiting boundary the indicators converge. By bounded convergence on the integral side and exchangeability on the tile side,
\[
 \int_0^1 w(s)|sB_A(s)|\,ds=\E[\delta w(q)]/24 .
\]
The lower facets of the convex hull of the paraboloid lifts of an
\(N\)-sample decompose its projected hull into tetrahedra with empty
circumballs. Their expected combined volume is
\(\binom N4\E[\delta(1-q)^{N-4}]/6\), including \(N=4\) directly.
General position holds almost surely. The identity follows by
taking \(w(s)=(1-s)^{N-4}\) and dividing by \(|A|\). Its weight is
positive in the interior. Finally both normalized volumes are
invariant under invertible affine maps.
\end{proof}

\section{Two questions about the comparison}
For five-facet polytopes, six points are the first sample size beyond the random tetrahedron identity \eqref{eq:five}. Does a tetrahedron still maximize \(C_K(6)\) in this class? There is only one new moment to compare. Write \(v_A(s)=|sB_A(s)|/|A|\). Since \(v_A(s)=v_A(1-s)\), the integral formula in Section~\ref{sec:width} gives
\[
 C_A(6)=\tfrac{15}{4}C_A(4)+60\int_0^1(s-\tfrac12)^2v_A(s)\,ds .
\]
For a combinatorial triangular prism \(A\), it would suffice to bound the excess in this last term over its tetrahedral value by \(\tfrac{15}{4}(C_T(4)-C_A(4))\). The vertex motion would then give the six-point comparison for every polytope with at most six vertices.

For constant width, even the single mass \(s=1/2\) gives a separate extremal problem. Which bodies of fixed width maximize \(|B_K(1/2)|/|K|\)? If \(g_K=\E X_1\) and \(m_u\) is a median of \(\langle u,X_1\rangle\), the support function of \(B_K(1/2)-g_K\) is \(\E|\langle u,X_1\rangle-m_u|\). Indeed, an optimal selector takes the upper half of the projection law, and subtracting the full mean cancels the median. For the unit ball this is \(3/8\) in every direction, giving the volume fraction \(27/512\). Fixing the width and a circumcenter gives a compact class. The integral formula for the support function and convergence of the projected laws give continuity under Hausdorff limits. A maximizer thus exists. The separation proved here gives no description of its shape.

\section*{AI statement}
GPT-6, Claude Opus~5.5, Gemini Carbon and Gemini Neon assisted with the proofs, computations, exposition and review.
The author takes full responsibility for all mathematical results and the contents of this manuscript.

\end{document}